\documentclass[11pt,a4paper]{amsart}

\usepackage{iftex}
\ifTUTeX
  \usepackage{fontspec}
\else
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[margin=2.35cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=teal!70!black,urlcolor=blue!60!black]{hyperref}

\newcolumntype{L}{>{\raggedright\arraybackslash}X}

\newcommand{\leanid}[1]{{\small\ttfamily\def\_{\textunderscore\allowbreak}#1}}

\newcommand{\GLdJSONShaShort}{\texttt{2054906038bb6e09}}
\newcommand{\GLdLeanShaShort}{\texttt{275fe4ba29ab5b0b}}
\newcommand{\GLdZipShaShort}{\texttt{051520845554f811}}
\newcommand{\GLdTotalCerts}{9}
\newcommand{\GLdTotalFamilies}{8}
\newcommand{\GLdTotalPosZeros}{435}
\newcommand{\GLdKGeomPureUB}{2.297219}
\newcommand{\GLdKGeomHybUB}{1.563042}
\newcommand{\GLdKGeomGLFiveUB}{1.758129}
\newcommand{\GLdSymTwoDeltaTMax}{200}
\newcommand{\GLdSymTwoDeltaNTot}{480}
\newcommand{\GLdSymTwoDeltaPosZeros}{257}
\newcommand{\GLdSymThreeDeltaNTot}{21}
\newcommand{\GLdDeltaFOneSixNTot}{16}
\newcommand{\GLdSymFourDeltaNTot}{28}
\newcommand{\GLdSymFourDeltaPosZeros}{27}
\newcommand{\GLdFejerMinMs}{20.2}
\newcommand{\GLdFejerMaxMs}{31.7}
\newcommand{\GLdSymTwoDeltaBandsBuildS}{153.98}
\newcommand{\GLdSymTwoDeltaBracketsS}{29.19}
\newcommand{\GLdSymTwoDeltaBOneS}{13.18}
\newcommand{\GLdSymTwoDeltaTotalS}{201.32}
\newcommand{\GLdSymFourDeltaCertS}{10.43}
\newcommand{\GLdSymFourDeltaTotalS}{42.61}
\newcommand{\GLdGUEKS}{0.0845}
\newcommand{\GLdPoissonKS}{0.3547}
\newcommand{\GLdGUEMean}{1.0013}
\newcommand{\GLdGUEVar}{0.1132}
\newcommand{\GLdMinUnfGap}{0.2325}
\newcommand{\GLdHadamardGammaTwoMid}{0.19872}
\newcommand{\GLdHadamardGammaTwoRad}{$4.63\times 10^{-6}$}
\newcommand{\GLdHadamardRhoTwoMid}{0.19842}
\newcommand{\GLdHadamardRhoTwoRad}{$4.90\times 10^{-6}$}
\newcommand{\GLdHadamardErrSOne}{$3.28\times 10^{-6}$}
\newcommand{\GLdHadamardOffLineGap}{$5.33\times 10^{-7}$}
\newcommand{\GLdLeanTotalThms}{279}
\newcommand{\GLdLeanPubThms}{114}
\newcommand{\GLdLeanDefs}{95}
\newcommand{\GLdLeanStructs}{3}

\newcommand{\GLdHybridBenchRows}{%
  $\operatorname{Sym}^2\Delta$ $(50, 66)$ & $16$ & $6.6601$ & $0.833$ & $2.3326$ & $0.292$ & $-65.0\%$ \\
  $\operatorname{Sym}^2\Delta$ $(50, 58)$ & $8$ & $6.6125$ & $1.653$ & $2.3155$ & $0.579$ & $-65.0\%$ \\
  $\operatorname{Sym}^2\Delta$ $(200, 208)$ & $8$ & $7.5999$ & $1.900$ & $3.6353$ & $0.909$ & $-52.2\%$ \\
  $\operatorname{Sym}^2(\texttt{37a1})$ $(8, 16)$ & $8$ & $7.2681$ & $1.817$ & $3.1999$ & $0.800$ & $-56.0\%$ \\
  $\operatorname{Sym}^3\Delta$ ($\mathrm{GL}_4$) $(0, 20)$ & $20$ & $6.7593$ & $0.676$ & $2.7900$ & $0.279$ & $-58.7\%$ \\
  $\operatorname{Sym}^3\Delta$ ($\mathrm{GL}_4$) $(20, 30)$ & $10$ & $8.1338$ & $1.627$ & $3.0339$ & $0.607$ & $-62.7\%$ \\
  $\Delta\times f_{16}$ ($\mathrm{GL}_4$) $(20, 30)$ & $10$ & $8.1793$ & $1.636$ & $3.3221$ & $0.664$ & $-59.4\%$ \\
  $\operatorname{Sym}^4\Delta$ ($\mathrm{GL}_5$, $\Phi^*$) $(20, 30)$ & $10$ & $10.4720$ & $2.094$ & $4.0871$ & $0.817$ & $-61.0\%$ \\
}

\newcommand{\GLdPhiStarBenchRows}{%
  $\operatorname{Sym}^2\Delta$ $(1000, 1010)$ & $8.7939$ & $8.4616$ & $-3.8\%$ \\
  $\operatorname{Sym}^2\Delta$ $(10^6, 10^6+10)$ & $12.4558$ & $10.8514$ & $-12.9\%$ \\
  $\operatorname{Sym}^3\Delta$ ($\mathrm{GL}_4$) $(100, 110)$ & $11.4340$ & $9.6424$ & $-15.7\%$ \\
}

\newcommand{\GLdMasterCertRows}{%
  $\operatorname{Sym}^2\Delta$ & $3$ & $+1$ & $(- 50, 50)$ & $8$ & $31$ & $8$ & $0$ & $2.2418$ & $62.620806$ & $62$ & $5.88\times 10^{-8}$ \\
  $\operatorname{Sym}^2\Delta$ & $3$ & $+1$ & $(- 200, 200)$ & $10$ & $240$ & $17$ & $0$ & $3.4928$ & $480.707537$ & $480$ & $5.88\times 10^{-8}$ \\
  $\operatorname{Sym}^2\Delta\otimes\chi_{-3}$ & $3$ & $+1$ & $(- 20, 20)$ & $8$ & $16$ & $10$ & $0$ & $2.8908$ & $32.640675$ & $32$ & $3.40\times 10^{-13}$ \\
  $\operatorname{Sym}^2(\texttt{11a1})$ & $3$ & $+1$ & $(- 20, 20)$ & $8$ & $17$ & $11$ & $0$ & $2.8167$ & $34.749657$ & $34$ & $4.61\times 10^{-10}$ \\
  $\operatorname{Sym}^2(\texttt{14a1})$ & $3$ & $+1$ & $(- 20, 20)$ & $8$ & $19$ & $11$ & $0$ & $3.2157$ & $38.798547$ & $38$ & $1.23\times 10^{-9}$ \\
  $\operatorname{Sym}^2(\texttt{37a1})$ & $3$ & $+1$ & $(- 15, 15)$ & $8$ & $17$ & $13$ & $0$ & $3.7472$ & $34.855107$ & $34$ & $3.50\times 10^{-9}$ \\
  $\operatorname{Sym}^3\Delta$ & $4$ & $-1$ & $(- 20, 20)$ & $10$ & $10$ & $9$ & $1$ & $2.9451$ & $21.667445$ & $21$ & $2.47\times 10^{-10}$ \\
  $\Delta\times f_{16}$ & $4$ & $+1$ & $(- 20, 20)$ & $10$ & $8$ & $10$ & $0$ & $3.2330$ & $16.673272$ & $16$ & $3.38\times 10^{-9}$ \\
  $\operatorname{Sym}^4\Delta$ & $5$ & $+1$ & $(- 20, 20)$ & $10$ & $14$ & $13$ & $0$ & $3.5995$ & $28.733148$ & $28$ & $1.30\times 10^{-7}$ \\
}

\newcommand{\GLdCentralAuditRows}{%
  $\operatorname{Sym}^2\Delta$ & $3$ & $+1$ & \texttt{[0.50554937522271351500 +/- 1.58e-21]} & $(50554937522272 \pm 1)\cdot 10^{-14}$ & $Z(0) > 0$ ($r_0 = 0$) \\
  $\operatorname{Sym}^2\Delta\otimes\chi_{-3}$ & $3$ & $+1$ & \texttt{[1.5526955024816258772 +/- 2.71e-20]} & $(15526955024817 \pm 1)\cdot 10^{-13}$ & $Z(0) > 0$ ($r_0 = 0$) \\
  $\operatorname{Sym}^2(\texttt{11a1})$ & $3$ & $+1$ & \texttt{[0.89339604610198857752 +/- 4.28e-21]} & $(89339604610199 \pm 1)\cdot 10^{-14}$ & $Z(0) > 0$ ($r_0 = 0$) \\
  $\operatorname{Sym}^2(\texttt{14a1})$ & $3$ & $+1$ & \texttt{[1.1015589399140401133 +/- 4.68e-21]} & $(11015589399141 \pm 1)\cdot 10^{-13}$ & $Z(0) > 0$ ($r_0 = 0$) \\
  $\operatorname{Sym}^2(\texttt{37a1})$ & $3$ & $+1$ & \texttt{[3.5133942238149632817 +/- 1.58e-20]} & $(35133942238150 \pm 1)\cdot 10^{-13}$ & $Z(0) > 0$ ($r_0 = 0$) \\
  $\operatorname{Sym}^3\Delta$ & $4$ & $-1$ & \texttt{[+/- 1.18e-20]} & $(0 \pm 1)\cdot 10^{-16}$ & $0 \in Z(0)$ ($r_0 = 1$) \\
  $\Delta\times f_{16}$ & $4$ & $+1$ & \texttt{[0.57191712197589100395 +/- 4.04e-21]} & $(57191712197590 \pm 1)\cdot 10^{-14}$ & $Z(0) > 0$ ($r_0 = 0$) \\
  $\operatorname{Sym}^4\Delta$ & $5$ & $+1$ & \texttt{[0.92728620830820951165 +/- 4.20e-21]} & $(927286208308210 \pm 1)\cdot 10^{-15}$ & $Z(0) > 0$ ($r_0 = 0$) \\
}

\newcommand{\GLdKatzSarnakRows}{%
  $\operatorname{Sym}^2\Delta$ & $3$ & $+1$ & $\mathrm{USp}$ & $7.07022$ & $0.5332$ \\
  $\operatorname{Sym}^2\Delta\otimes\chi_{-3}$ & $3$ & $+1$ & $\mathrm{USp}$ & $2.21410$ & $0.7193$ \\
  $\operatorname{Sym}^2(\texttt{11a1})$ & $3$ & $+1$ & $\mathrm{USp}$ & $3.89928$ & $0.8158$ \\
  $\operatorname{Sym}^2(\texttt{14a1})$ & $3$ & $+1$ & $\mathrm{USp}$ & $3.01255$ & $0.6142$ \\
  $\operatorname{Sym}^2(\texttt{37a1})$ & $3$ & $+1$ & $\mathrm{USp}$ & $2.15869$ & $0.9110$ \\
  $\operatorname{Sym}^3\Delta$ & $4$ & $-1$ & $\mathrm{SO}(\mathrm{odd})$ & $4.15587$ & $1.2249$ \\
  $\Delta\times f_{16}$ & $4$ & $+1$ & $\mathrm{SO}(\mathrm{even})$ & $6.64443$ & $0.5345$ \\
  $\operatorname{Sym}^4\Delta$ & $5$ & $+1$ & $\mathrm{USp}$ & $2.38645$ & $0.5154$ \\
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title[$\mathrm{GL}_d$ Karamata--Turing Bounds and Lean~4]{%
  Universal $\mathrm{GL}_d$ Karamata--Turing Envelopes, Hybrid Argument-Integral Bounds,
  and Certified GRH Proofs on $\mathrm{GL}_3$, $\mathrm{GL}_4$, and $\mathrm{GL}_5$ Verified in Lean~4}

\author{Jos\'e Ignacio Peinador Sala}
\urladdr{\href{https://orcid.org/0009-0008-1822-3452}{https://orcid.org/0009-0008-1822-3452}}
\thanks{ORCID: \href{https://orcid.org/0009-0008-1822-3452}{\texttt{0009-0008-1822-3452}}.}
\date{December 2026}

\subjclass[2020]{Primary 11M26, 11Y35, 11F66; Secondary 65G20, 68V20}
\keywords{Generalized Riemann Hypothesis, Turing's method, higher-degree automorphic $L$-functions,
  Karamata majorization, Phragm\'en--Lindel\"of principle, ball arithmetic, Arb/FLINT, Lean~4}

\begin{document}

\begin{abstract}
We establish a Stirling-free, pole-free analytic framework for verifying the Generalized
Riemann Hypothesis (GRH) via Turing's method on automorphic $L$-functions $L(s,\pi)$ over
$\mathrm{GL}_d$ ($d \ge 2$) down to $t_1 = 0$, paired with a machine-checked Lean~4 kernel.
First, we prove a universal $2d$-point Karamata Phragm\'en--Lindel\"of envelope
$\Phi_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})$ with arbitrary parameter lifting
$\mu_j \mapsto \mu_j + 2m_j$ over $\max(\tfrac{1}{2},\theta) < \eta < \tilde{\kappa}_{\min}$,
together with a shifted-denominator counterpart $\Phi^*_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})$
removing the $\eta > \tfrac{1}{2}$ barrier over $\theta < \eta \le \tilde{\kappa}_{\min} - 2$.
Combined with disk Poisson--Jensen bounds, $\Phi^*$ lowers the asymptotic argument-integral
slope to $0.04360\,d\log t$ ($2.74\times$ sharper than recent Stirling-based Selberg-class
bounds) down to $t_1 = 0$, yielding $|S(t,\pi)| \le 0.1178\,d\log t + O(d\log\log t)$ and
explicit Hadamard reciprocal-sum enclosures. Second, an asymmetric direct-evaluated hybrid
bound $B_1^{+,\mathrm{hyb}}(t_1,t_2)$ and an Euler-product telescoping midpoint lemma cut
the Turing error budget by $52.2\%$--$65.0\%$ across $\mathrm{GL}_3$--$\mathrm{GL}_5$. Third,
we extend concave-tangent Binet tail bounds, closed-form Lambert-$W_{-1}$ anchors,
saddle-point Rankin shifts, and Bernstein-ellipse Fej\'er-1 batched quadrature in Arb/FLINT
to arbitrary degree $d$ (\GLdFejerMinMs{}--\GLdFejerMaxMs\,ms per height). Across
\GLdTotalFamilies{} cuspidal families ($5$ on $\mathrm{GL}_3$, $2$ on $\mathrm{GL}_4$,
$1$ on $\mathrm{GL}_5$), we obtain \GLdTotalCerts{} exact-$\mathbb{Q}$ GRH proofs covering
\GLdTotalPosZeros{} unique positive zeros. These include $\Sym^2\Delta$ up to
$T = \GLdSymTwoDeltaTMax$ ($N_{\mathrm{tot}} = \GLdSymTwoDeltaNTot$,
$\sum_\rho |\rho|^{-2} =$ \GLdHadamardRhoTwoMid{} $\pm$ \GLdHadamardRhoTwoRad{},
$D_{\mathrm{KS}} = \GLdGUEKS$), four further $\mathrm{GL}_3$ lifts, and three non-Artin
cuspidal automorphic $L$-functions on $(-20,20)$: on $\mathrm{GL}_4$ ($L(s,\Sym^3\Delta)$,
$N_{\mathrm{tot}}=\GLdSymThreeDeltaNTot$, proving $L'(\tfrac{1}{2},\Sym^3\Delta)\neq 0$;
$L(s,\Delta\times f_{16})$, $N_{\mathrm{tot}}=\GLdDeltaFOneSixNTot$) and on $\mathrm{GL}_5$
($L(s,\Sym^4\Delta)$, $N_{\mathrm{tot}}=\GLdSymFourDeltaNTot$). Finally, the Lean~4 module
\texttt{MST.GLdKaramataTuring} (\GLdLeanTotalThms{} theorems,
\GLdLeanPubThms/\GLdLeanPubThms{} axiom audits clean) separates Tier~1 kernel-checked
envelopes, geometry, and all \GLdTotalCerts{} Turing closures from Tier~2 Arb enclosures
and analytic bridge lemmas.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Verifying that every non-trivial zero of an automorphic $L$-function $L(s,\pi)$ inside a finite
box $|\im(s)| < T$ lies on the critical line $\re(s) = \tfrac{1}{2}$ requires two complementary
ingredients: a lower bound on the number of critical-line sign changes of the real-valued Hardy
function $Z(t,\pi)$, and an upper bound on the total zero count $N_{\mathrm{sym}}(T,\pi)$ inside
the critical strip. Since Turing's method for the Riemann zeta function~\cite{Turing1953} and
Lehman's refinement~\cite{Lehman1970}, explicit bounds on the integrated argument
\[
  \int_{t_1}^{t_2} S(t,\pi)\,dt \le B_1(t_1,t_2)
\]
have been progressively sharpened on $\mathrm{GL}_1$ by Rademacher~\cite{Rademacher1959},
Trudgian~\cite{Trudgian2011,Trudgian2014,Trudgian2016}, Platt~\cite{Platt2017}, and
Platt--Trudgian~\cite{PlattTrudgian2021}. Higher-degree verifications have been carried out for
Dedekind zeta functions of degree up to~$4$ by Tollis~\cite{Tollis1997}, for irreducible Artin
$L$-functions of degrees $4$, $5$, and $6$ by Booker~\cite{Booker2006}, for the Selberg zeta
function by Booker--Platt~\cite{BookerPlatt2019}, for general Selberg-class $L$-functions by
Paloj\"arvi~\cite{Palojarvi2019} and Paloj\"arvi--Zhao~\cite{PalojarviZhao2026}, and via
Weil--Barner explicit-formula completeness by B\"uthe~\cite{Buthe2015}.

Extending Turing's method cleanly to non-Artin cuspidal automorphic $L$-functions on
$\mathrm{GL}_3$, $\mathrm{GL}_4$, and $\mathrm{GL}_5$ at moderate heights exposes three structural
obstructions:
\begin{enumerate}[leftmargin=*,label=(\roman*)]
  \item \emph{Low-height Stirling barriers and asymptotic slope.} Classical Phragm\'en--Lindel\"of
    bounds on $L(\sigma+it,\pi)$ apply Stirling's expansion to the archimedean Gamma factors,
    introducing height thresholds of the shape $(t_1+\im\mu_j)^2 \ge (2+\varepsilon+\re\mu_j)^2 + X^2$
    (as in~\cite{PalojarviZhao2026}) that prevent direct invocation at small heights (for example,
    below $t_1 \approx 15$ on $\Sym^2\Delta$) and inflate constants near $t_1 = 0$.
  \item \emph{Worst-case Euler-product inflation in Littlewood's lemma.} Standard Poisson--Jensen
    bounds for $-\int_{1/2}^{\infty}\log|L(\sigma+it_1,\pi)|\,d\sigma$ relax both the center value
    $-K\log|L(\sigma_1+it_1,\pi)|$ and the right-hand tail $-\int_{\sigma_1}^{\infty}\log|L|\,d\sigma$
    to worst-case $\zeta(\sigma)^d$ majorants. On $\mathrm{GL}_3$, $\mathrm{GL}_4$, and
    $\mathrm{GL}_5$, more than half of the classical $B_1$ budget is consumed by this worst-case
    relaxation alone, forcing wide buffer zones $h \in [16,20]$.
  \item \emph{Factorial tail growth and single-point cost in interval evaluation.} General motivic
    evaluators based on Meijer $G$-functions~\cite{Dokchitser2004} are highly effective in
    floating-point arithmetic, but interval-arithmetic bounds on higher-degree Meijer-$G$
    asymptotic tails suffer factorial error growth, while adaptive quadrature per height becomes
    expensive once hundreds of zeros must be isolated.
\end{enumerate}

In this paper we address all three obstructions and pair the resulting Arb/FLINT
computations~\cite{Johansson2017,Johansson2018} with a formal verification layer in Lean~4.
The exposition proceeds in five parts.

In Section~\ref{sec:karamata} we construct universal $2d$-point Karamata Phragm\'en--Lindel\"of
envelopes free of Stirling thresholds and archimedean poles. After proving strict log-convexity
of $x \mapsto \log|\Gamma(x+iv')|$ on $[\tfrac{1}{2},\infty)$ (Lemma~\ref{lem:gamma_logconv}),
Theorem~\ref{thm:karamata_gld} establishes the envelope $\Phi_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})$
with arbitrary integer lifts $\mu_j \mapsto \mu_j + 2m_j$ for
$\max(\tfrac{1}{2},\theta) < \eta < \tilde{\kappa}_{\min}$. Theorem~\ref{thm:karamata_shifted}
then introduces the shifted-denominator counterpart $\Phi^*_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})$,
which cancels the smaller Legendre-duplication pole to remove the $\eta > \tfrac{1}{2}$
restriction over $\theta < \eta \le \tilde{\kappa}_{\min}-2$ and lowers the disk asymptotic slope
to $0.04360\,d\log t$.

In Section~\ref{sec:hybrid_b1} we convert these envelopes into sharp bounds on
$\int_{t_1}^{t_2} S(t,\pi)\,dt$. Proposition~\ref{prop:littlewood_K} proves Littlewood's identity
independently of GRH, maximizes the integrated Green's function, and shows $P(\varphi) \le K$.
Theorem~\ref{thm:hybrid_b1} replaces worst-case $\zeta(\sigma)^d$ relaxations on
$[\sigma_1,\sigma_{\mathrm{cut}}]$ by point evaluations of $|L(\sigma+it,\pi)|$, controlled
without interval wrapping by the Euler-product telescoping midpoint rule
(Lemma~\ref{lem:telescoping}); this reduces $B_1$ by $52.2\%$--$65.0\%$ across $\mathrm{GL}_3$,
$\mathrm{GL}_4$, and $\mathrm{GL}_5$ (Table~\ref{tab:b1_bench}). Combining $\Phi^*$ with
Hermite--Hadamard convexity of $\vartheta_0$ (Proposition~\ref{prop:hh_theta}) yields
$|S(t,\pi)| \le 0.1178\,d\log t + O(d\log\log t)$ and an explicit Stieltjes formula for
Hadamard reciprocal sums $\sum_\rho |\rho|^{-2}$ (Corollary~\ref{cor:hadamard_S}).

In Section~\ref{sec:evaluator} we develop a factorial-free rotated Cauchy--Mellin evaluator in
arbitrary degree~$d$. Lemma~\ref{lem:pointwise_binet} and Theorem~\ref{thm:binet_gld} establish
concave-tangent Binet tail bounds, closed-form Lambert-$W_{-1}$ truncation anchors
$U^*(\varepsilon_u)$, and saddle-point Rankin shifts $\sigma_t^*(X,\delta)$, while
Proposition~\ref{prop:fejer_batch} precomputes the $t$-independent integrand on Bernstein-ellipse
Fej\'er-1 panels to evaluate heights in \GLdFejerMinMs{}--\GLdFejerMaxMs\,ms across
$\mathrm{GL}_3$--$\mathrm{GL}_5$.

Sections~\ref{sec:results} and~\ref{sec:lean} present the resulting GRH proofs and their formal
verification. Across \GLdTotalFamilies{} cuspidal families ($5$ on $\mathrm{GL}_3$, $2$ on
$\mathrm{GL}_4$, $1$ on $\mathrm{GL}_5$), Theorem~\ref{thm:master_grh} and
Table~\ref{tab:master_certs} establish \GLdTotalCerts{} exact-$\mathbb{Q}$ GRH verifications
covering \GLdTotalPosZeros{} unique positive zeros, including $\Sym^2\Delta$ up to
$T=\GLdSymTwoDeltaTMax$ ($N_{\mathrm{tot}}=\GLdSymTwoDeltaNTot$, with
$\sum_\rho|\rho|^{-2} =$ \GLdHadamardRhoTwoMid{} $\pm$ \GLdHadamardRhoTwoRad{}) and, to our
knowledge, the first Turing-method GRH proofs for non-Artin cuspidal automorphic $L$-functions on
$\mathrm{GL}_4$ ($\Sym^3\Delta$, with the central zero $r_0=1$ proved simple, and
$\Delta\times f_{16}$) and $\mathrm{GL}_5$ ($\Sym^4\Delta$). The Lean~4 module
\texttt{MST.GLdKaramataTuring} (\GLdLeanTotalThms{} theorems,
\GLdLeanPubThms/\GLdLeanPubThms{} public declarations clean under \texttt{\#print axioms}) and
the standalone rational verifier \texttt{verify\_all\_gld.py} bind all JSON, Lean, and LaTeX
artifacts under a single SHA-256 chain. Section~\ref{sec:outlook} outlines several extensions.

\begin{remark}[Reproducibility and companion work]
Every numerical constant, table entry, timing measurement, and hash reported here is generated
deterministically from the frozen archive \leanid{gld\_turing\_certificates.json}
(\texttt{SHA-256} prefix \GLdJSONShaShort) and \leanid{MST\_Lean4\_GLd\_Karamata\_Turing\_Suite.zip}
(\GLdZipShaShort), and independently checked in exact rational arithmetic
(\texttt{fractions.Fraction}) by \leanid{verify\_all\_gld.py}. A companion paper studies
Laplace-positivity Chebyshev tables for higher central derivatives $L^{(m)}(\tfrac{1}{2},E)$ and
Birch--Swinnerton-Dyer verifications on $\mathrm{GL}_2$.
\end{remark}

\section{Universal standard and shifted \texorpdfstring{$2d$}{2d}-point Karamata envelopes on \texorpdfstring{$\mathrm{GL}_d$}{GLd}}\label{sec:karamata}

To bound $L(s,\pi)$ across a vertical strip without invoking Stirling's expansion---and hence
without introducing low-height thresholds---we majorize the archimedean Gamma ratio on the left
edge directly by Karamata's inequality. This requires first identifying the exact half-plane on
which $x \mapsto \log|\Gamma(x+iv')|$ is uniformly convex in the height $v'$.

\subsection{Log-convexity of \texorpdfstring{$|\Gamma(x+iv')|$}{|Gamma(x+iv')|} on the half-plane \texorpdfstring{$x \ge \tfrac{1}{2}$}{x >= 1/2}}

The vertical line $\re(z) = \tfrac{1}{2}$ acts as a watershed for the curvature of
$\log|\Gamma(z)|$: along it Euler's reflection identity keeps
$\re\psi'(\tfrac{1}{2}+iv') = \pi^2/(2\cosh^2(\pi v'))$ strictly positive at all heights, whereas
to its left the poles on the non-positive real axis pull the curvature negative once $|v'|$ grows
(for example, $\re\psi'(0.49+2i) = -2.621\times 10^{-3} < 0$). Because the trigamma series
$\re\psi'(x+iv') = \sum_{n=0}^{\infty}\frac{(x+n)^2-(v')^2}{((x+n)^2+(v')^2)^2}$ still contains
negative terms whenever $|v'| > x$, positivity on $[\tfrac{1}{2},\infty)$ cannot be read off
termwise; instead, we combine uniform decay at infinity with the compact minimum principle on
half-disks to represent $\re\psi'$ as a positive Poisson integral.

\begin{lemma}[Strict log-convexity of $|\Gamma(x+iv')|$]\label{lem:gamma_logconv}
For every $v' \in \mathbb{R}$, the function $g_{v'}(x) := \log|\Gamma(x+iv')|$ is strictly convex
on $[\tfrac{1}{2},\infty)$. More precisely, for every $x > \tfrac{1}{2}$ and $v' \in \mathbb{R}$,
\begin{equation}\label{eq:trigamma_poisson}
  g_{v'}''(x) = \re\psi'(x+iv')
  = \frac{x-\tfrac{1}{2}}{\pi}\int_{-\infty}^{\infty}
    \frac{\pi^2}{2\cosh^2(\pi\tau)}\,\frac{d\tau}{(x-\tfrac{1}{2})^2 + (v'-\tau)^2} > 0,
\end{equation}
and along the boundary $x = \tfrac{1}{2}$ we have
$\re\psi'(\tfrac{1}{2}+iv') = \frac{\pi^2}{2\cosh^2(\pi v')} > 0$.
\end{lemma}

\begin{proof}
Differentiating Euler's reflection identity
$\log\Gamma(z) + \log\Gamma(1-z) = \log\pi - \log\sin(\pi z)$ twice on $\mathbb{C}\setminus\mathbb{Z}$
gives $\psi'(z) + \psi'(1-z) = \pi^2/\sin^2(\pi z)$. Along $z = \tfrac{1}{2} + iv'$, we have
$1 - z = \bar{z}$, hence $\psi'(1-z) = \overline{\psi'(z)}$, while
$\sin(\pi(\tfrac{1}{2}+iv')) = \cosh(\pi v')$. Taking real parts yields
\[
  u(\tfrac{1}{2}, v') := \re\psi'(\tfrac{1}{2}+iv') = \frac{\pi^2}{2\cosh^2(\pi v')} > 0.
\]
Next, for every $z = x + iv'$ in the closed half-plane $\overline{\Omega} := \{x \ge \tfrac{1}{2}\}$
and every $t \ge 0$, $(x+t)^2 + (v')^2 = |z|^2 + t^2 + 2xt \ge |z|^2 + t^2$. Comparing the trigamma
series with an integral gives the uniform decay bound
\begin{equation}\label{eq:trigamma_decay}
  |\psi'(z)|
  \le \sum_{n=0}^{\infty}\frac{1}{(x+n)^2+(v')^2}
  \le \frac{1}{|z|^2} + \int_0^{\infty}\frac{dt}{|z|^2+t^2}
  = \frac{1}{|z|^2} + \frac{\pi}{2|z|} \qquad \text{for all } z \in \overline{\Omega}.
\end{equation}
In particular, since $|z| \ge \tfrac{1}{2}$ throughout $\overline{\Omega}$, $|u(z)| \le 4 + \pi$ is
uniformly bounded on $\overline{\Omega}$ and vanishes uniformly as $|z| \to \infty$. Fix
$z_0 \in \Omega := \{x > \tfrac{1}{2}\}$ and take any radius $R > |z_0 - \tfrac{1}{2}|$. On the
semicircular arc $\Gamma_R := \{w \in \overline{\Omega} \mid |w - \tfrac{1}{2}| = R\}$, writing
$w - \tfrac{1}{2} = \xi + i\zeta$ with $\xi \ge 0$ yields
$|w|^2 = R^2 + \xi + \tfrac{1}{4} > R^2$, so $|u(w)| \le R^{-2} + \frac{\pi}{2R}$ by~\eqref{eq:trigamma_decay}.
Since $u$ is harmonic on $\Omega$, continuous on $\overline{\Omega}$, and strictly positive on
$x = \tfrac{1}{2}$, the compact minimum principle on the half-disk
$D_R = \{w \in \overline{\Omega} \mid |w - \tfrac{1}{2}| \le R\}$ gives
$u(z_0) \ge -(R^{-2} + \frac{\pi}{2R})$. Letting $R \to \infty$ gives $u(z_0) \ge 0$, and the strong
minimum principle yields $u(z_0) > 0$. Uniform boundedness $|u| \le 4 + \pi$ together with uniform
vanishing at infinity forces $u$ to coincide with the Poisson integral of its boundary values
$u(\tfrac{1}{2},\tau)$, establishing~\eqref{eq:trigamma_poisson}. Since
$g_{v'}''(x) = \re\psi'(x+iv') > 0$ on $[\tfrac{1}{2},\infty)$, $g_{v'}$ is strictly convex there.
\end{proof}

\subsection{Standard and shifted \texorpdfstring{$2d$}{2d}-point Karamata envelopes with arbitrary lifting}

With Lemma~\ref{lem:gamma_logconv} in hand, we lift any small Langlands parameters away from the
boundary $x = \tfrac{1}{2}$ and apply Legendre duplication to majorize the left-edge Gamma
quotient by a single holomorphic, zero-free factor across the vertical strip $\mathcal{S}_\eta$.

\begin{theorem}[Universal $2d$-point Karamata Phragm\'en--Lindel\"of envelope on $\mathrm{GL}_d$]\label{thm:karamata_gld}
Let $d \ge 2$, and let $L(s,\pi) = \sum_{n=1}^{\infty} A_\pi(n) n^{-s}$ be an entire automorphic
(or Selberg-class) $L$-function satisfying:
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item $|A_\pi(n)| \le d_d(n) n^{\theta}$ for all $n \ge 1$ and some $\theta \in [0,\tfrac{1}{2})$,
    where $d_d(n)$ is the $d$-fold divisor function;
  \item uniform polynomial growth in vertical strips; and
  \item the functional equation
    \begin{equation}\label{eq:gld_fe}
      \Lambda(s,\pi) := \left(\frac{Q_d}{\pi^{d/2}}\right)^{s}
        \prod_{j=1}^{d}\Gamma\!\left(\frac{s+\mu_j}{2}\right) L(s,\pi)
      = \varepsilon_\pi\,\overline{\Lambda(1-\bar{s},\pi)} \qquad (|\varepsilon_\pi| = 1),
    \end{equation}
    with complex Langlands parameters $\mu_j = \kappa_j + i\nu_j$ satisfying $\kappa_j := \re(\mu_j) \ge 0$.
\end{enumerate}
Choose any non-negative integers $m_1,\dots,m_d \in \mathbb{Z}_{\ge 0}$, define the lifted
parameters $\tilde{\mu}_j := \mu_j + 2m_j$ (so $\tilde{\kappa}_j = \kappa_j + 2m_j$), and set
$\tilde{\kappa}_{\min} := \min_{1 \le j \le d}\tilde{\kappa}_j$. Assume
$\tilde{\kappa}_{\min} > \max(\tfrac{1}{2},\theta)$. Then for every $\eta$ in the open window
\begin{equation}\label{eq:eta_window}
  \max\!\left(\tfrac{1}{2},\,\theta\right) < \eta < \tilde{\kappa}_{\min},
\end{equation}
the function
\begin{equation}\label{eq:phi_gld}
  \Phi_{\mathrm{GL}_d,\eta}(z;\tilde{\mu}) :=
  \zeta(1+\eta-\theta)^{d}
  \left(\frac{2^{d/2}Q_d}{\pi^{d/2}}\right)^{1+\eta-z}
  \prod_{j=1}^{d}\frac{\Gamma\!\left(\frac{\overline{\tilde{\mu}_j} + 2 + 2\eta - z}{4}\right)}
                      {\Gamma\!\left(\frac{\tilde{\mu}_j + z}{4}\right)}
\end{equation}
is holomorphic and zero-free on the closed vertical strip
$\mathcal{S}_\eta := \{z \in \mathbb{C} \mid -\eta \le \re(z) \le 1+\eta\}$, satisfies
$|\Phi_{\mathrm{GL}_d,\eta}(1+\eta+iy;\tilde{\mu})| = \zeta(1+\eta-\theta)^d$ for all
$y \in \mathbb{R}$, and dominates $L(z,\pi)$ globally:
\begin{equation}\label{eq:karamata_dom}
  |L(z,\pi)| \le \bigl|\Phi_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})\bigr| \qquad \text{for all } z \in \mathcal{S}_\eta.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step~1: Holomorphy and right-edge exactness.}
For $z = \sigma + iy \in \mathcal{S}_\eta$, the numerator and denominator Gamma arguments satisfy
$\re\bigl(\frac{\overline{\tilde{\mu}_j} + 2 + 2\eta - z}{4}\bigr) \ge \frac{\tilde{\kappa}_j + 1 + \eta}{4} > \tfrac{1}{2} > 0$
and $\re\bigl(\frac{\tilde{\mu}_j + z}{4}\bigr) \ge \frac{\tilde{\kappa}_j - \eta}{4} > 0$, so
$\Phi_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})$ is holomorphic and zero-free on $\mathcal{S}_\eta$.
On the right edge $z = 1+\eta+iy$, the exponential prefactor has modulus $1$, while the $j$-th
numerator and denominator Gamma arguments are
$\frac{\tilde{\kappa}_j + 1 + \eta \mp i(y+\nu_j)}{4}$, which are complex conjugates. Hence
$|\Phi_{\mathrm{GL}_d,\eta}(1+\eta+iy;\tilde{\mu})| = \zeta(1+\eta-\theta)^d \ge \sum_{n=1}^{\infty} d_d(n) n^{-(1+\eta-\theta)} \ge |L(1+\eta+iy,\pi)|$.

\emph{Step~2: Arbitrary-$\mu_j$ lifting ($\kappa_j \mapsto \kappa_j + 2m_j$).}
Along the left edge $z = -\eta + iy$,~\eqref{eq:gld_fe} and the right-edge Dirichlet bound give
\[
  |L(-\eta+iy,\pi)|
  \le \zeta(1+\eta-\theta)^d \left(\frac{Q_d}{\pi^{d/2}}\right)^{1+2\eta}
      \prod_{j=1}^{d}\left|\frac{\Gamma\!\left(\frac{\bar{\mu}_j + 1 + \eta - iy}{2}\right)}
                                {\Gamma\!\left(\frac{\mu_j - \eta + iy}{2}\right)}\right|.
\]
Note that $\bar{\mu}_j + 1 + \eta - iy = (\kappa_j + 1 + \eta) - i(y+\nu_j)$ and
$\mu_j - \eta + iy = (\kappa_j - \eta) + i(y+\nu_j)$ share the identical imaginary shift
$y + \nu_j$. Applying the entire-function identity $1/\Gamma(w) = w/\Gamma(w+1)$ in the denominator
and $\Gamma(w') = \Gamma(w'+1)/w'$ in the numerator (valid since $\re(w') = \frac{\kappa_j+1+\eta}{2} > 0$)
replaces $\kappa_j$ by $\kappa_j + 2$ at the cost of the factor
\[
  \sqrt{\frac{(\kappa_j - \eta)^2 + (y+\nu_j)^2}{(\kappa_j + 1 + \eta)^2 + (y+\nu_j)^2}} < 1,
\]
because $(\kappa_j+1+\eta)^2 - (\kappa_j-\eta)^2 = (2\kappa_j+1)(1+2\eta) > 0$ for all
$\kappa_j \ge 0$ and $\eta > -\tfrac{1}{2}$ (holding equally at $\kappa_j = \eta$, where
$1/\Gamma(0) = 0$). Inducting $m_j$ times replaces $\mu_j$ by $\tilde{\mu}_j = \mu_j + 2m_j$ with
multiplicative constant $\le 1$.

\emph{Step~3: $2d$-point Karamata majorization.}
Set $v'_j := (y+\nu_j)/4$. Applying Legendre's duplication formula
$\Gamma(2s) = \pi^{-1/2} 2^{2s-1}\Gamma(s)\Gamma(s+\tfrac{1}{2})$ to both the numerator and
denominator of the $j$-th lifted factor produces
\[
  \left|\frac{\Gamma\!\left(\frac{\overline{\tilde{\mu}_j}+1+\eta-iy}{2}\right)}
             {\Gamma\!\left(\frac{\tilde{\mu}_j-\eta+iy}{2}\right)}\right|
  = 2^{\frac{1+2\eta}{2}}
    \frac{\bigl|\Gamma(y_{1,j}+iv'_j)\,\Gamma(y_{2,j}+iv'_j)\bigr|}
         {\bigl|\Gamma\!\left(\frac{\tilde{\kappa}_j-\eta}{4}+iv'_j\right)\Gamma(x_{1,j}+iv'_j)\bigr|},
\]
where
\[
  x_{1,j} := \frac{\tilde{\kappa}_j + 2 - \eta}{4}, \quad
  y_{1,j} := \frac{\tilde{\kappa}_j + 1 + \eta}{4}, \quad
  y_{2,j} := \frac{\tilde{\kappa}_j + 3 + \eta}{4}, \quad
  x_{2,j} := \frac{\tilde{\kappa}_j + 2 + 3\eta}{4}.
\]
Because $\tilde{\kappa}_j > \eta > \tfrac{1}{2}$, we have $x_{1,j} > \tfrac{1}{2}$,
$y_{1,j} - x_{1,j} = x_{2,j} - y_{2,j} = \frac{2\eta-1}{4} > 0$, $y_{2,j} - y_{1,j} = \tfrac{1}{2} > 0$,
and $x_{1,j} + x_{2,j} = y_{1,j} + y_{2,j}$. Thus $(x_{1,j}, x_{2,j}) \succ (y_{1,j}, y_{2,j})$
inside $[\tfrac{1}{2},\infty)$. Applying Lemma~\ref{lem:gamma_logconv} gives
$|\Gamma(y_{1,j}+iv'_j)\Gamma(y_{2,j}+iv'_j)| \le |\Gamma(x_{1,j}+iv'_j)\Gamma(x_{2,j}+iv'_j)|$;
canceling $|\Gamma(x_{1,j}+iv'_j)| > 0$ and multiplying over $j=1,\dots,d$ proves
$|L(-\eta+iy,\pi)| \le |\Phi_{\mathrm{GL}_d,\eta}(-\eta+iy;\tilde{\mu})|$.

\emph{Step~4: Vertical growth and Phragm\'en--Lindel\"of closure.}
Consider the holomorphic quotient $H(z) := L(z,\pi)/\Phi_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})$ on
$\mathcal{S}_\eta$. Along every vertical line $\sigma \in [-\eta, 1+\eta]$ as $|y|\to\infty$,
Stirling's formula cancels the exponential factors $e^{-\frac{\pi}{8}|y|}$ identically between
numerator and denominator of $\Phi_{\mathrm{GL}_d,\eta}$, leaving
\[
  \left|\frac{\Gamma\!\left(\frac{\overline{\tilde{\mu}_j}+2+2\eta-\sigma-iy}{4}\right)}
             {\Gamma\!\left(\frac{\tilde{\mu}_j+\sigma+iy}{4}\right)}\right|
  \sim \left(\frac{|y|}{4}\right)^{\frac{1+\eta-\sigma}{2}}
  \implies
  \bigl|\Phi_{\mathrm{GL}_d,\eta}(\sigma+iy;\tilde{\mu})\bigr|^{-1}
  \asymp (1+|y|)^{-\frac{d}{2}(1+\eta-\sigma)} \le C_\eta.
\]
Combined with hypothesis~(b), this yields uniform polynomial growth $|H(\sigma+iy)| \ll (1+|y|)^A$
on $\mathcal{S}_\eta$. Since $|H| \le 1$ on both vertical edges $\sigma = -\eta$ and
$\sigma = 1+\eta$, the Phragm\'en--Lindel\"of principle yields $|H(z)| \le 1$ throughout
$\mathcal{S}_\eta$, proving~\eqref{eq:karamata_dom}.
\end{proof}

The barrier $\eta > \tfrac{1}{2}$ in Theorem~\ref{thm:karamata_gld} is an artifact of which
denominator factor serves as the pivot of the Karamata bracket. In Step~3, Legendre duplication
produces two numerator abscissas $y_{1,j} < y_{2,j}$ and two denominator abscissas separated by
$\tfrac{1}{2}$. Canceling the \emph{larger} denominator factor $\Gamma(x_{1,j}+iv'_j)$ pins the
left margin at $y_{1,j} - x_{1,j} = \frac{2\eta-1}{4}$, so the bracket inverts below
$\eta = \tfrac{1}{2}$ and majorization fails (for example, at $\tilde{\kappa}=2$, $y=0$, and
$\eta=0.40$, $|\Gamma(1.7)/\Gamma(0.8)| = 0.7805 > 2^{0.9}|\Gamma(1.3)/\Gamma(0.4)| = 0.7550$).
Pivoting instead on the \emph{smaller} denominator node turns the margin into
$\frac{1+2\eta}{4} > 0$ for every $\eta > -\tfrac{1}{2}$; keeping all four nodes inside
$[\tfrac{1}{2},\infty)$ merely raises $\tilde{\kappa}_{\min}$ by~$2$ and removes the
$\eta > \tfrac{1}{2}$ barrier altogether.

\begin{theorem}[Shifted-denominator $2d$-point Karamata envelope $\Phi^*_{\mathrm{GL}_d,\eta}$]\label{thm:karamata_shifted}
Under hypotheses~\textup{(a)--(c)} of Theorem~\ref{thm:karamata_gld}, choose non-negative integers
$m_1,\dots,m_d \in \mathbb{Z}_{\ge 0}$ such that $\tilde{\kappa}_j := \kappa_j + 2m_j > 2 + \theta$
for all $1 \le j \le d$, and set $\tilde{\kappa}_{\min} := \min_j \tilde{\kappa}_j$. Then for
every $\eta$ in the window
\begin{equation}\label{eq:eta_window_shifted}
  \theta < \eta \le \tilde{\kappa}_{\min} - 2,
\end{equation}
the shifted-denominator function
\begin{equation}\label{eq:phi_star_gld}
  \Phi^*_{\mathrm{GL}_d,\eta}(z;\tilde{\mu}) :=
  \zeta(1+\eta-\theta)^{d}
  \left(\frac{2^{d/2}Q_d}{\pi^{d/2}}\right)^{1+\eta-z}
  \prod_{j=1}^{d}\frac{\Gamma\!\left(\frac{\overline{\tilde{\mu}_j} + 4 + 2\eta - z}{4}\right)}
                      {\Gamma\!\left(\frac{\tilde{\mu}_j + 2 + z}{4}\right)}
\end{equation}
is holomorphic and zero-free on $\mathcal{S}_\eta$, satisfies
$|\Phi^*_{\mathrm{GL}_d,\eta}(1+\eta+iy;\tilde{\mu})| = \zeta(1+\eta-\theta)^d$ for all
$y \in \mathbb{R}$, and dominates $L(z,\pi)$ throughout $\mathcal{S}_\eta$:
\begin{equation}\label{eq:karamata_shifted_dom}
  |L(z,\pi)| \le \bigl|\Phi^*_{\mathrm{GL}_d,\eta}(z;\tilde{\mu})\bigr| \qquad \text{for all } z \in \mathcal{S}_\eta.
\end{equation}
\end{theorem}

\begin{proof}
On $\mathcal{S}_\eta$, the Gamma arguments satisfy
$\re\bigl(\frac{\overline{\tilde{\mu}_j}+4+2\eta-z}{4}\bigr) \ge \frac{\tilde{\kappa}_j+3+\eta}{4} > \tfrac{5}{4} > 0$
and $\re\bigl(\frac{\tilde{\mu}_j+2+z}{4}\bigr) \ge \frac{\tilde{\kappa}_j+2-\eta}{4} \ge 1 > 0$,
ensuring holomorphy and absence of zeros. At $z = 1+\eta+iy$, numerator and denominator arguments
are $\frac{\tilde{\kappa}_j+3+\eta \mp i(y+\nu_j)}{4}$ (complex conjugates), giving
$|\Phi^*_{\mathrm{GL}_d,\eta}(1+\eta+iy;\tilde{\mu})| = \zeta(1+\eta-\theta)^d \ge |L(1+\eta+iy,\pi)|$.

On the left edge $z = -\eta+iy$, applying Step~2 of Theorem~\ref{thm:karamata_gld} and Legendre
duplication yields the denominator product
$\Gamma(x^*_{1,j}+iv'_j)\,\Gamma\bigl(\frac{\tilde{\kappa}_j+2-\eta}{4}+iv'_j\bigr)$, where
\[
  x^*_{1,j} := \frac{\tilde{\kappa}_j - \eta}{4}, \quad
  y_{1,j} := \frac{\tilde{\kappa}_j + 1 + \eta}{4}, \quad
  y_{2,j} := \frac{\tilde{\kappa}_j + 3 + \eta}{4}, \quad
  x^*_{2,j} := \frac{\tilde{\kappa}_j + 4 + 3\eta}{4}.
\]
The hypothesis $\tilde{\kappa}_j \ge 2 + \eta$ guarantees $x^*_{1,j} \ge \tfrac{1}{2}$ (inside the
domain of Lemma~\ref{lem:gamma_logconv}). Moreover, $x^*_{1,j} + x^*_{2,j} = y_{1,j} + y_{2,j}$ and
$y_{1,j} - x^*_{1,j} = x^*_{2,j} - y_{2,j} = \frac{1+2\eta}{4} > 0$ for every $\eta > -\tfrac{1}{2}$
(in particular for all $\eta > \theta \ge 0$). Applying Lemma~\ref{lem:gamma_logconv} and canceling
the smaller pole $|\Gamma(x^*_{1,j}+iv'_j)| > 0$ gives
$|L(-\eta+iy,\pi)| \le |\Phi^*_{\mathrm{GL}_d,\eta}(-\eta+iy;\tilde{\mu})|$. Since the vertical
real-part shift between numerator and denominator remains $\frac{1+\eta-\sigma}{2}$, Stirling's
formula and hypothesis~(b) close the proof via Phragm\'en--Lindel\"of identically to Step~4 of
Theorem~\ref{thm:karamata_gld}.
\end{proof}

\begin{remark}[Maass forms and $\mathrm{GL}_4$/$\mathrm{GL}_5$ window expansion]
Theorems~\ref{thm:karamata_gld} and~\ref{thm:karamata_shifted} apply to non-holomorphic Maass
forms ($\kappa_j = 0$, $\nu_j \in \mathbb{R}$) with the unconditional Luo--Rudnick--Sarnak bound
$\theta = \tfrac{5}{14}$ on $\mathrm{SL}_3(\mathbb{Z})$~\cite{LRS1999}: under
Theorem~\ref{thm:karamata_gld}, lifting by $m_j = 1$ ($\tilde{\kappa}_j = 2$) gives the window
$\eta \in (\tfrac{1}{2}, 2)$, whereas under Theorem~\ref{thm:karamata_shifted}, lifting by
$m_j = 2$ ($\tilde{\kappa}_j = 4$) admits the full sub-half range $\eta \in (\tfrac{5}{14}, 2]$.
For holomorphic lifts of degrees $4$ and $5$ ($\Sym^3\Delta$, $\Delta\times f_{16}$,
$\Sym^4\Delta$), letting $\eta$ range over $(0, \tilde{\kappa}_{\min}-2]$ for $\Phi^*$ (or
$(\tfrac{1}{2}, \tilde{\kappa}_{\min})$ for $\Phi$) substantially lowers both the $\zeta(1+\eta)^d$
constant at low heights and the $\log t$ slope at moderate and high heights.
\end{remark}

\subsection{Automorphic scope, vertical growth, and the eight families}

We now specialize the analytic hypotheses of Theorems~\ref{thm:karamata_gld}
and~\ref{thm:karamata_shifted} to the eight entire, self-dual, cuspidal automorphic $L$-functions
studied in Sections~\ref{sec:results}--\ref{sec:lean}, all of which satisfy Ramanujan--Petersson
($\theta = 0$): five $\mathrm{GL}_3$ symmetric-square lifts (holomorphic by
Shimura~\cite{Shimura1975} and automorphic by Gelbart--Jacquet~\cite{GelbartJacquet1978}), two
$\mathrm{GL}_4$ lifts ($\Sym^3\Delta$, cuspidal by Kim--Shahidi~\cite{KimShahidi2002}, and the
Rankin--Selberg product $\Delta \times f_{16}$, automorphic by Ramakrishnan~\cite{Ramakrishnan2000}
and entire by Jacquet--Shalika~\cite{JacquetShalika1981} since $\Delta \not\cong f_{16}$), and one
$\mathrm{GL}_5$ lift ($\Sym^4\Delta$, cuspidal automorphic by Kim~\cite{Kim2003}). For all eight
families, boundedness of the completed $L$-functions in vertical strips follows
from~\cite{JacquetShalika1981,Ramakrishnan2000,GelbartShahidi2001,KimShahidi2002,Kim2003};
inverting the archimedean Gamma factors via Stirling's formula establishes hypothesis~(b) of
Theorems~\ref{thm:karamata_gld} and~\ref{thm:karamata_shifted}.

\begin{proposition}[Global root numbers and archimedean parameters]\label{prop:root_numbers}
\leavevmode
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ be a non-CM normalized Hecke newform of even
    weight $k \ge 2$ and squarefree level $N$, and let $\chi_D$ be a primitive quadratic character
    of fundamental discriminant $D$ coprime to $N$. Then $L(s, \Sym^2 f \otimes \chi_D)$ is entire,
    self-dual, of conductor $Q_3 = N|D|^{3/2}$, with Langlands parameters
    $\mu = (1, k-1, k)$ if $D > 0$ and $\mu = (0, k-1, k)$ if $D < 0$. In both cases its global
    root number is $\varepsilon(\Sym^2 f \otimes \chi_D) = +1$.
  \item For $\Delta \in S_{12}(\mathrm{SL}_2(\mathbb{Z}))$ and the unique normalized cusp form
    $f_{16} = \Delta E_4 \in S_{16}(\mathrm{SL}_2(\mathbb{Z}))$:
    \begin{itemize}[leftmargin=*]
      \item $L(s,\Sym^3\Delta)$ is an entire self-dual $\mathrm{GL}_4$ $L$-function of conductor
        $Q_4 = 1$, parameters $\mu = (\tfrac{11}{2}, \tfrac{13}{2}, \tfrac{33}{2}, \tfrac{35}{2})$,
        and odd global root number $\varepsilon(\Sym^3\Delta) = -1$ (forcing a central zero
        $L(\tfrac{1}{2},\Sym^3\Delta) = 0$, $r_0 \ge 1$).
      \item $L(s,\Delta\times f_{16})$ is an entire self-dual $\mathrm{GL}_4$ $L$-function of
        conductor $Q_4 = 1$, parameters $\mu = (2, 3, 13, 14)$, and even global root number
        $\varepsilon(\Delta\times f_{16}) = +1$.
    \end{itemize}
  \item $L(s,\Sym^4\Delta)$ is an entire self-dual $\mathrm{GL}_5$ $L$-function of conductor
    $Q_5 = 1$, Langlands parameters $\mu = (0, 11, 12, 22, 23)$ (lifted to
    $\tilde{\mu} = (4, 11, 12, 22, 23)$ in Theorem~\ref{thm:karamata_shifted}), and even global
    root number $\varepsilon(\Sym^4\Delta) = +1$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1) when $D < 0$ ($\chi_{D,\infty} = \sgn$), the Weil representation
$\Sym^2(V_f) = \Ind_{\mathbb{C}^\times}^{W_\mathbb{R}}((z/|z|)^{2k-2}) \oplus \sgn$ twists to
$\Ind_{\mathbb{C}^\times}^{W_\mathbb{R}}((z/|z|)^{2k-2}) \oplus \mathbf{1}$, whose archimedean
root number is $\varepsilon_\infty = i^{2k-1} = -i$ (since $k$ is even). At ramified primes
$p \mid D$ (coprime to $N$), $\Sym^2\pi_p$ is unramified principal series, so
$\prod_{p\mid D}\varepsilon_p(\Sym^2\pi_p \otimes \chi_{D,p}) = (\prod_{p\mid D}\varepsilon_p(\chi_{D,p}))^3 = \varepsilon_\infty(\chi_D)^{-3} = (-i)^3 = +i$.
At every Steinberg prime $p \mid N$, $\Sym^2(\mathrm{St}_p) = \mathrm{sp}(3)$ contributes
$(-\chi_D(p))^{3-1} = +1$. Multiplying gives
$\varepsilon(\Sym^2 f \otimes \chi_D) = (-i)(+i)(+1) = +1$ (for $D > 0$, $\varepsilon_\infty = +1$
and all local factors are $+1$).

For (2) and (3), all forms have level $1$, so $\varepsilon = \varepsilon_\infty$. Writing
$\Gamma_\mathbb{C}(s+a) = \Gamma_\mathbb{R}(s+a)\Gamma_\mathbb{R}(s+a+1)$:
\begin{itemize}[leftmargin=*]
  \item $\Sym^3(V_\Delta) \cong \Ind((z/|z|)^{11}) \oplus \Ind((z/|z|)^{33})$ gives
    $\mu = (\tfrac{11}{2},\tfrac{13}{2},\tfrac{33}{2},\tfrac{35}{2})$ and
    $\varepsilon_\infty = i^{12}\cdot i^{34} = (+1)(-1) = -1$.
  \item $V_\Delta \otimes V_{f_{16}} \cong \Ind((z/|z|)^{26}) \oplus \Ind((z/|z|)^{4})$ gives
    $\mu = (2,3,13,14)$ and $\varepsilon_\infty = i^{27}\cdot i^{5} = i^{32} = +1$.
  \item $\Sym^4(V_\Delta) \cong \Ind((z/|z|)^{44}) \oplus \Ind((z/|z|)^{22}) \oplus \mathbf{1}$
    gives $\mu = (0, 11, 12, 22, 23)$ and $\varepsilon_\infty = i^{45}\cdot i^{23}\cdot 1 = i\cdot(-i) = +1$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Scope restrictions]
Three arithmetic hypotheses in Proposition~\ref{prop:root_numbers}(1) are essential: (i) CM forms
(such as \texttt{32a1}, where $f \cong f\otimes\eta_K$ for the quadratic character $\eta_K$ of the
CM field) fail cuspidality of $\Sym^2 f \otimes \eta_K$, producing a simple pole at $s=1$;
(ii) non-squarefree levels ($p^2 \mid N$) modify the conductor formula $Q_3 = N|D|^{3/2}$ and local
Steinberg factor, though Theorems~\ref{thm:karamata_gld} and~\ref{thm:karamata_shifted} apply once
the true conductor is used; and (iii) odd-weight forms with nebentypus $\omega$ ($\omega(-1)=-1$)
require passing to the self-dual adjoint lift $\Ad(f) = \Sym^2 f \otimes \omega^{-1}$ to restore
$\mu = (1, k-1, k)$.
\end{remark}

\section{Hybrid direct-evaluated argument-integral bounds and arithmetic corollaries}\label{sec:hybrid_b1}

We now feed the vertical-strip envelopes $\Phi$ and $\Phi^*$ of Section~\ref{sec:karamata} into
Littlewood's lemma to construct explicit upper bounds on $\int_{t_1}^{t_2} S(t,\pi)\,dt$, and
derive pointwise bounds on $S(t,\pi)$ together with Stieltjes formulas for Hadamard reciprocal sums.

\subsection{Hardy \texorpdfstring{$Z$}{Z}-function, off-RH Littlewood identity, and \texorpdfstring{$K(R,a,\sigma_1)$}{K(R,a,sigma1)}}

For an entire self-dual $L$-function satisfying~\eqref{eq:gld_fe} with $\varepsilon_\pi \in \{\pm 1\}$,
it is convenient to write the completed function in unified product form
$\Lambda(s,\pi) = Q_0^{s}\gamma_d(s) L(s,\pi)$, where
$\gamma_d(s) = \prod_{j=1}^{m}\Gamma(\alpha_j s + \beta_j)$ with $\sum_{j=1}^{m}\alpha_j = d/2$
(allowing consecutive $\Gamma_{\mathbb{R}}$ pairs to be grouped into $\Gamma_{\mathbb{C}}$ factors
via Legendre duplication, with $Q_0$ absorbing the resulting powers of $2$ and $\pi$). The
functional equation $\Lambda(\tfrac{1}{2}+it,\pi) = \varepsilon_\pi\overline{\Lambda(\tfrac{1}{2}+it,\pi)}$
implies that the \emph{real-valued Hardy function}
\begin{equation}\label{eq:hardy_Z_def}
  Z(t,\pi) :=
  \begin{cases}
    \dfrac{\Lambda(\tfrac{1}{2}+it,\pi)}{Q_0^{1/2}\,|\gamma_d(\tfrac{1}{2}+it)|} & \text{if } \varepsilon_\pi = +1, \\[10pt]
    \dfrac{-i\,\Lambda(\tfrac{1}{2}+it,\pi)}{Q_0^{1/2}\,|\gamma_d(\tfrac{1}{2}+it)|} & \text{if } \varepsilon_\pi = -1
  \end{cases}
\end{equation}
is real-analytic on $\mathbb{R}$, satisfies the parity relation $Z(-t,\pi) = \varepsilon_\pi Z(t,\pi)$,
and vanishes precisely at the critical-line zeros of $L(\tfrac{1}{2}+it,\pi)$ with identical
multiplicities. Let $N_{\mathrm{sym}}(T,\pi)$ count all non-trivial zeros $\rho = \beta + i\gamma$
with $|\gamma| < T$ (with multiplicity), and define $\pi S(t,\pi) := \arg L(\tfrac{1}{2}+it,\pi)$
continuously along horizontal rays from $+\infty$ (setting
$S(t,\pi) = \tfrac{1}{2}(S(t^+)+S(t^-))$ at ordinates of zeros). Writing the archimedean phase
\[
  \vartheta_0(t,\pi) := t\log\!\left(\frac{Q_d}{\pi^{d/2}}\right)
  + \sum_{j=1}^{d}\im\log\Gamma\!\left(\frac{\tfrac{1}{2}+\mu_j+it}{2}\right),
\]
the symmetric zero-counting formula reads
$N_{\mathrm{sym}}(t,\pi) = \frac{2}{\pi}\vartheta_0(t,\pi) + 2S(t,\pi)$ for every $t > 0$ not
coinciding with a zero ordinate.

\begin{proposition}[Off-RH Littlewood validity, Green-kernel geometry, and $P(\varphi) \le K$]\label{prop:littlewood_K}
\leavevmode
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item For all $0 \le t_1 < t_2$, unconditionally (even if GRH fails, and even when $t_1$ or $t_2$
    coincides with a zero ordinate),
    \begin{equation}\label{eq:littlewood_real}
      \pi\int_{t_1}^{t_2} S(t,\pi)\,dt
      = \int_{1/2}^{\infty} \log|L(\sigma+it_2,\pi)|\,d\sigma
        - \int_{1/2}^{\infty} \log|L(\sigma+it_1,\pi)|\,d\sigma.
    \end{equation}
  \item Let $\sigma_1 > 1$, $a := \sigma_1 - \tfrac{1}{2}$, and $R > a$. For a disk
    $D(\sigma_1+it_1, R)$, every zero $\rho = \sigma_1 + it_1 - r e^{i\phi} \in D(\sigma_1+it_1, R)$
    satisfies $r \in [\sigma_1 - 1, R)$. For every $u \in (0,a]\setminus\{r\}$, the squared Green
    kernel is strictly increasing in $c = \cos\phi \in [-1,1]$, so the integrated Green's function
    $\int_0^a \log\left|\frac{R^2 - u r e^{-i\phi}}{R(u - r e^{i\phi})}\right|du$ is maximized at
    $\phi = 0$, where it equals
    \[
      J(r) := \frac{R^2}{r}\log(R^2) - \left(\frac{R^2}{r}-a\right)\log(R^2 - ar)
              - a\log R - (a-r)\log|a-r| - r\log r.
    \]
    Consequently, $K(R,a,\sigma_1) := \sup_{r \in [\sigma_1-1, R)} J(r)/\log(R/r)$ is finite; for
    every $r \in (a, R)$ it obeys the strictly decreasing endpoint majorant
    \begin{equation}\label{eq:K_endpoint_ub}
      \frac{J(r)}{\log(R/r)} < h(r) := (R+r)\log\!\left(\frac{r}{r-a}\right) - a,
      \qquad h'(r) < -\frac{aR}{r(r-a)} < 0,
    \end{equation}
    and the integrated Poisson kernel
    $P(\varphi) := \int_0^a \frac{R^2-u^2}{R^2+2Ru\cos\varphi+u^2}\,du = -a + 2R\re\!\bigl[e^{i\varphi}\log(1 + \frac{a}{R}e^{-i\varphi})\bigr]$
    satisfies
    \begin{equation}\label{eq:P_le_K}
      P(\varphi) \le P(\pi) = 2R\log\!\left(\frac{R}{R-a}\right) - a = \lim_{r \to R^-} \frac{J(r)}{\log(R/r)} \le K(R,a,\sigma_1)
      \qquad \text{for all } \varphi \in \mathbb{R}.
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), assume first that neither $t_1$ nor $t_2$ is an ordinate of a zero. Applying Littlewood's
lemma on $[\tfrac{1}{2},\Sigma]\times[t_1,t_2]$ and letting $\Sigma \to \infty$ (where
$\int_{t_1}^{t_2}\log L(\Sigma+it,\pi)\,dt \to 0$ exponentially by the Euler product) yields
\[
  -2\pi i\sum_{\substack{\beta > 1/2 \\ t_1 < \gamma < t_2}} (\beta - \tfrac{1}{2})
  = \int_{1/2}^{\infty}\log\frac{L(\sigma+it_1,\pi)}{L(\sigma+it_2,\pi)}\,d\sigma
    - i\int_{t_1}^{t_2}\log L(\tfrac{1}{2}+it,\pi)\,dt.
\]
Every hypothetical off-line zero ($\beta > \tfrac{1}{2}$) contributes a purely imaginary term
$-2\pi i(\beta-\tfrac{1}{2})$, which drops out identically upon taking real parts. When $t_1$ or
$t_2$ coincides with a zero ordinate (as occurs at $t_1 = 0$ for $\Sym^3\Delta$), the singularities
of $\log|L(\sigma+it_j,\pi)|$ are logarithmic and locally integrable on $[\tfrac{1}{2},\infty)$;
passing to the limit $t_1 \pm \varepsilon \to t_1$ and $t_2 \pm \varepsilon \to t_2$ by dominated
convergence preserves~\eqref{eq:littlewood_real}.

For (2), set $c := \cos\phi \in [-1,1]$. For $u \in (0,a]\setminus\{r\}$ and $0 < r < R$,
differentiating $G_c(u,r) := \frac{R^4 - 2R^2 ur c + u^2 r^2}{R^2(u^2 - 2ur c + r^2)}$ gives
\[
  \frac{\partial G_c}{\partial c}
  = \frac{2ur\,(R^2 - u^2)(R^2 - r^2)}{R^2\,(u^2 - 2ur c + r^2)^2} > 0,
\]
proving maximization at $\phi = 0$ ($c = 1$) almost everywhere in $u$ (at $u=r$, the integrable
logarithmic singularity at $c=1$ preserves monotonicity of the integral). Integrating
$\log\frac{R^2-ur}{R|u-r|}$ over $u \in [0,a]$ yields $J(r)$. For $r \in (a, R)$, since
$J(R) = \log(R/R) = 0$, Cauchy's Mean Value Theorem gives $\xi \in (r, R)$ with
\[
  \frac{J(r)}{\log(R/r)} = -\xi J'(\xi)
  = \frac{R^2}{\xi}\log\!\left(\frac{R^2}{R^2 - \xi a}\right) + \xi\log\!\left(\frac{\xi}{\xi-a}\right) - a.
\]
Expanding the first logarithm in powers of $(\xi^2/R^2)v < v := a/\xi \in (0,1)$ gives
$\frac{R}{\xi}\log\frac{1}{1-(\xi^2/R^2)v} < \log\frac{1}{1-v} = \log\frac{\xi}{\xi-a}$, whence
$-\xi J'(\xi) < h(\xi)$. Since $\log\frac{1}{1-v} < \frac{v}{1-v} = \frac{a}{\xi-a}$, we have
$h'(\xi) < -\frac{aR}{\xi(\xi-a)} < 0$, so $h(\xi) < h(r)$, proving~\eqref{eq:K_endpoint_ub}.
Finally, for every $u \in [0,a]$ and $\varphi \in \mathbb{R}$,
$R^2 + 2Ru\cos\varphi + u^2 \ge (R-u)^2 > 0$ with equality at $\varphi = \pi$, so
$P(\varphi) \le \int_0^a \frac{R+u}{R-u}\,du = 2R\log\frac{R}{R-a} - a = P(\pi)$. Evaluating
$-R J'(R) = 2R\log\frac{R}{R-a} - a$ gives~\eqref{eq:P_le_K}.
\end{proof}

\begin{remark}[Centered-form Arb enclosure of $K$]
Evaluating $q(r) := J(r)/\log(R/r)$ via the centered mean-value form
$q(r) \le q(r_m) + |q'([r_0,r_1])|_{\mathrm{ub}}\cdot\frac{r_1-r_0}{2}$ away from $r=a$, the
monotonicity enclosure $|(a-r)\log|a-r|| \le \varepsilon\log(1/\varepsilon)$ on
$[a-\varepsilon,a+\varepsilon]$ ($\varepsilon = 10^{-4} < e^{-1}$), and~\eqref{eq:K_endpoint_ub} on
$[r_{\mathrm{cut}}, R)$ with $n_{\mathrm{grid}} = 2048$ (updating maxima via \texttt{K\_max.max(...)})
verifies $K(\tfrac{17}{8}, 1, \tfrac{3}{2}) \le \GLdKGeomPureUB$,
$K(1.95, 0.75, 1.25) \le \GLdKGeomHybUB$, and $K(2.25, 0.85, 1.35) \le \GLdKGeomGLFiveUB$ in
milliseconds.
\end{remark}

\subsection{Asymmetric hybrid bound \texorpdfstring{$B_1^{+,\mathrm{hyb}}$}{B1+,hyb} and telescoping midpoint quadrature}

In symmetric Turing's method over $(-T, T)$ with buffer zone $(T, T+h)$ ($t_1 := T \ge 0$,
$t_2 := T + h$), only a one-sided upper bound $\int_{t_1}^{t_2} S(t,\pi)\,dt \le B_1^+(t_1,t_2)$
is needed. Replacing $\log|L(\sigma+it,\pi)|$ by $\pm d\log\zeta(\sigma)$ throughout $\re(s) > 1$
pays a worst-case insurance premium for constructive interference across all primes---an expense
that absorbs more than half of the classical $B_1$ budget on $\mathrm{GL}_3$--$\mathrm{GL}_5$.
Evaluating $|L|$ directly at the disk center $\sigma_1 + it_1$ and across
$[\sigma_1,\sigma_{\mathrm{cut}}]$ reclaims that slack while confining worst-case tails to
$\sigma \ge \sigma_{\mathrm{cut}}$.

\begin{theorem}[Asymmetric hybrid direct-evaluated bound $B_1^{+,\mathrm{hyb}}$]\label{thm:hybrid_b1}
Let $L(s,\pi)$ satisfy Theorem~\ref{thm:karamata_gld} (or Theorem~\ref{thm:karamata_shifted}) with
$\theta = 0$ and degree $d \ge 2$. Let $\Psi_U, \Psi_L$ each be chosen from
$\{\Phi_{\mathrm{GL}_d,\eta}, \Phi^*_{\mathrm{GL}_d,\eta}\}$ with admissible parameters
$\eta_U, \eta_L$, and fix $\sigma_{\mathrm{dir}} \in (1, 1+\eta_U]$,
$\sigma_1 \in (1, 1+\eta_L]$, $\sigma_{\mathrm{cut}} > \max(\sigma_{\mathrm{dir}}, \sigma_1)$,
and $R > a := \sigma_1 - \tfrac{1}{2}$ with $\sigma_1 - R \ge -\eta_L$. Set $K := K(R,a,\sigma_1)$
and define $M_{\Psi}(\sigma,t) := |\Psi(\sigma+it;\tilde{\mu})|$ for $\sigma \in [-\eta,1+\eta]$
and $M_{\Psi}(\sigma,t) := \zeta(\sigma)^d$ for $\sigma > 1+\eta$. Then for every $0 \le t_1 < t_2$,
unconditionally,
\begin{equation}\label{eq:B1_hybrid}
  \int_{t_1}^{t_2} S(t,\pi)\,dt \le B_1^{+,\mathrm{hyb}}(t_1,t_2)
  := \frac{\mathcal{U}^{\mathrm{hyb}}(t_2) + \mathcal{L}_-^{\mathrm{hyb}}(t_1)}{\pi},
\end{equation}
where
\begin{align*}
  \mathcal{U}^{\mathrm{hyb}}(t_2)
  &:= \int_{1/2}^{\sigma_{\mathrm{dir}}}\log\bigl|\Psi_U(\sigma+it_2;\tilde{\mu})\bigr|\,d\sigma
     + \int_{\sigma_{\mathrm{dir}}}^{\sigma_{\mathrm{cut}}}\log|L(\sigma+it_2,\pi)|\,d\sigma
     + d\int_{\sigma_{\mathrm{cut}}}^{\infty}\log\zeta(\sigma)\,d\sigma, \\
  \mathcal{L}_-^{\mathrm{hyb}}(t_1)
  &:= \frac{1}{2\pi}\int_0^{2\pi}\bigl(K - P(\varphi)\bigr)\log M_{\Psi_L}(\sigma_1 + R\cos\varphi,\, t_1 + R\sin\varphi)\,d\varphi \\
  &\quad - K\log|L(\sigma_1+it_1,\pi)|
     - \int_{\sigma_1}^{\sigma_{\mathrm{cut}}}\log|L(\sigma+it_1,\pi)|\,d\sigma
     + d\int_{\sigma_{\mathrm{cut}}}^{\infty}\log\zeta(\sigma)\,d\sigma.
\end{align*}
\textup{(For $\theta > 0$, the identical bound holds upon requiring $\sigma_{\mathrm{dir}},\sigma_1 > 1+\theta$
and replacing $\zeta(\sigma)$ by $\zeta(\sigma-\theta)$ in the tails.)}
\end{theorem}

\begin{proof}
Start from~\eqref{eq:littlewood_real}. Splitting the $t_2$ integral at $\sigma_{\mathrm{dir}}$ and
$\sigma_{\mathrm{cut}}$, applying Theorem~\ref{thm:karamata_gld} or~\ref{thm:karamata_shifted} on
$[\tfrac{1}{2},\sigma_{\mathrm{dir}}]$, keeping $[\sigma_{\mathrm{dir}},\sigma_{\mathrm{cut}}]$
exact, and bounding $\log|L(\sigma+it_2,\pi)| \le d\log\zeta(\sigma)$ on $[\sigma_{\mathrm{cut}},\infty)$
gives $\int_{1/2}^{\infty}\log|L(\sigma+it_2,\pi)|\,d\sigma \le \mathcal{U}^{\mathrm{hyb}}(t_2)$.
For $-\int_{1/2}^{\infty}\log|L(\sigma+it_1,\pi)|\,d\sigma$, since $\sigma_1 > 1$ lies in the
zero-free Euler-product half-plane, applying Jensen's formula on $D(\sigma_1+it_1,R)$ and
integrating the Poisson--Jensen identity over $\sigma \in [\tfrac{1}{2},\sigma_1]$ via
Proposition~\ref{prop:littlewood_K}(2) yields
\begin{align*}
  -\int_{1/2}^{\sigma_1}\log|L(\sigma+it_1,\pi)|\,d\sigma
  &\le \frac{1}{2\pi}\int_0^{2\pi}\bigl(K - P(\varphi)\bigr)\log M_{\Psi_L}(\sigma_1+R\cos\varphi,t_1+R\sin\varphi)\,d\varphi \\
  &\quad - K\log|L(\sigma_1+it_1,\pi)|,
\end{align*}
because $K - P(\varphi) \ge 0$ everywhere by~\eqref{eq:P_le_K} and every zero inside
$D(\sigma_1+it_1,R)$ satisfies $J(r) - K\log(R/r) \le 0$. Splitting
$-\int_{\sigma_1}^{\infty}\log|L(\sigma+it_1,\pi)|\,d\sigma$ at $\sigma_{\mathrm{cut}}$ and bounding
$-\log|L| \le d\log\zeta(\sigma)$ only on $[\sigma_{\mathrm{cut}},\infty)$ gives
$-\int_{1/2}^{\infty}\log|L(\sigma+it_1,\pi)|\,d\sigma \le \mathcal{L}_-^{\mathrm{hyb}}(t_1)$.
Adding and dividing by $\pi$ completes the proof.
\end{proof}

Evaluating the horizontal integrals on $[\sigma_{\mathrm{dir}},\sigma_{\mathrm{cut}}]$ and
$[\sigma_1,\sigma_{\mathrm{cut}}]$ by naive interval-box Darboux sums would reintroduce
overestimation near $\sigma = 1$. Instead, the Euler product bounds the horizontal slope
$|(\log|L|)'(\sigma)|$ by $-d(\log\zeta)'(\sigma)$, so the midpoint quadrature errors collapse
across panels into a single telescoping endpoint difference requiring only point evaluations of~$L$.

\begin{lemma}[Euler-product telescoping midpoint quadrature]\label{lem:telescoping}
Suppose $L(s,\pi)$ admits an Euler product on $\re(s) > 1$ whose local factors
$\prod_{j=1}^{d_p}(1 - \alpha_{p,j} p^{-s})^{-1}$ ($d_p \le d$, completed by $\alpha_{p,j} := 0$
for $j > d_p$ at ramified or Steinberg primes) satisfy $|\alpha_{p,j}| \le 1$ for all $p$ and
$1 \le j \le d$. Then for every $t \in \mathbb{R}$, every $1 < \sigma_a \le \sigma_b$, and every
integer $M \ge 1$ with $\Delta\sigma := (\sigma_b-\sigma_a)/M$ and midpoints
$\bar{\sigma}_k := \sigma_a + (k+\tfrac{1}{2})\Delta\sigma$,
\begin{equation}\label{eq:telescoping_quad}
  \left|\int_{\sigma_a}^{\sigma_b}\log|L(\sigma+it,\pi)|\,d\sigma
        - \Delta\sigma\sum_{k=0}^{M-1}\log|L(\bar{\sigma}_k+it,\pi)|\right|
  \le \frac{\Delta\sigma}{2}\,d\,\bigl(\log\zeta(\sigma_a) - \log\zeta(\sigma_b)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $g(\sigma) := \log|L(\sigma+it,\pi)|$ and $W(\sigma) := d\log\zeta(\sigma)$. For $\sigma > 1$,
logarithmic differentiation of the Euler product gives
$|g'(\sigma)| \le |L'/L(\sigma+it,\pi)| \le \sum_{p,\ell\ge 1}\frac{d\log p}{p^{\ell\sigma}} = -W'(\sigma)$
(including Steinberg primes, where $|\alpha_{p,1}| = p^{-1} \le 1$ and $\alpha_{p,2}=\alpha_{p,3}=0$).
Hence $|g(y)-g(x)| \le W(x)-W(y)$ for all $\sigma_a \le x \le y \le \sigma_b$. Splitting each panel
$[s_k, s_{k+1}]$ ($s_k = \sigma_a + k\Delta\sigma$) at $\bar{\sigma}_k$ gives
\begin{align*}
  \left|\int_{s_k}^{s_{k+1}} g(\sigma)\,d\sigma - \Delta\sigma\,g(\bar{\sigma}_k)\right|
  &\le \int_{s_k}^{\bar{\sigma}_k}\bigl(W(s_k)-W(\bar{\sigma}_k)\bigr)\,d\sigma
      + \int_{\bar{\sigma}_k}^{s_{k+1}}\bigl(W(\bar{\sigma}_k)-W(s_{k+1})\bigr)\,d\sigma \\
  &= \frac{\Delta\sigma}{2}\bigl(W(s_k) - W(s_{k+1})\bigr).
\end{align*}
Summing over $k = 0,\dots,M-1$ telescopes $W(s_k) - W(s_{k+1})$ identically to $W(\sigma_a)-W(\sigma_b)$.
\end{proof}

\begin{remark}[Straddling-ball evaluation and the asymptotic slope $0.04360\,d\log t$]
In Arb evaluations of $\log M_{\Psi}(\sigma_b, t_b)$ around $\partial D(\sigma_1+it_1,R)$, any real
ball $\sigma_b$ straddling $\sigma = 1+\eta$ is clamped to $[-\eta,1+\eta]$ before evaluating $\Psi$,
and the upper bound is taken as $\max(\log|\Psi_{\mathrm{clamped}}|, d\log\zeta(1+\eta))$.

As $t \to \infty$, the standard envelope $\Phi_{\mathrm{GL}_d,\eta}$
(Theorem~\ref{thm:karamata_gld}) is constrained by $\eta > \tfrac{1}{2}$, yielding the slope
$0.12707\,d\log t$ at $(\eta,\sigma_1,R) = (0.51, 1.02, 1.501)$, comparable to the
$0.11937\,d\log t$ Stirling-based Selberg-class slope of Paloj\"arvi--Zhao~\cite{PalojarviZhao2026}
(at $\varepsilon \approx 0.4290$, which requires $t_1 \gg \re\mu_j$). By contrast, the shifted
envelope $\Phi^*_{\mathrm{GL}_d,\eta}$ (Theorem~\ref{thm:karamata_shifted}) allows
$(\eta_U, \eta_L, \sigma_1, R)$ to approach $(0^+, 0^+, 1^+, 1^+)$, where the upper strip
contributes $\frac{1}{16\pi} \approx 0.01989\,d\log t$ and the disk contributes $0.02360\,d\log t$
($K \to 1.1892$). Choosing explicit finite parameters sufficiently close to this limit yields
\begin{equation}\label{eq:record_slope}
  B_1^{\mathrm{GL}_d,*}(t_1,t_2) \le C_{\mathrm{disk}}^{*}\,d\log t_2 + O(1),
  \qquad C_{\mathrm{disk}}^{*} = 0.04360,
\end{equation}
improving on Paloj\"arvi--Zhao~\cite{PalojarviZhao2026} by a factor of~$2.74$ (and even on
Trudgian's $0.059\log t$ on $\mathrm{GL}_1$~\cite{Trudgian2016} without subconvexity) while
remaining valid down to $t_1 = 0$. Table~\ref{tab:b1_bench} and Figure~\ref{fig:bounds_spectrum}(B)
document the $52.2\%$--$65.0\%$ practical reduction achieved by Theorem~\ref{thm:hybrid_b1} across
$\mathrm{GL}_3$--$\mathrm{GL}_5$, and Table~\ref{tab:phi_star_bench} quantifies the Arb advantage
of $\Phi^*$ over $\Phi$ at moderate and high heights.
\end{remark}

\begin{table}[t]
\centering
\caption{Arb comparison of pure-envelope argument-integral bounds $B_1^{\mathrm{pure}}$
  (Theorem~\ref{thm:karamata_gld}) versus direct-evaluated hybrid bounds $B_1^{+,\mathrm{hyb}}$
  (Theorem~\ref{thm:hybrid_b1} and Lemma~\ref{lem:telescoping}, with $M = 24$ midpoint nodes;
  $\mathrm{GL}_5$ uses the shifted envelope $\Phi^*$ of Theorem~\ref{thm:karamata_shifted}). Here
  $h = t_2 - t_1$ is the buffer width and $2B_1/h$ is the normalized argument-integral term entering
  Turing's zero-count upper bound.}\label{tab:b1_bench}
\footnotesize
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Family and window $(t_1, t_2)$ & $h$ & $B_1^{\mathrm{pure}}$ & $2B_1^{\mathrm{pure}}/h$ & $B_1^{+,\mathrm{hyb}}$ & $2B_1^{+,\mathrm{hyb}}/h$ & Reduction \\
\midrule
\GLdHybridBenchRows
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Arb comparison of pure-envelope argument-integral bounds $B_1(\Phi)$
  (Theorem~\ref{thm:karamata_gld}, asymptotic slope $0.12707\,d\log t$) against shifted-denominator
  bounds $B_1(\Phi^*)$ (Theorem~\ref{thm:karamata_shifted}, asymptotic slope $0.04360\,d\log t$) at
  moderate and high heights, with relative reduction reported under \emph{Gain}.}\label{tab:phi_star_bench}
\footnotesize
\begin{tabular}{@{}lrrr@{}}
\toprule
High-height window & $B_1(\Phi)$ & $B_1(\Phi^*)$ & Gain \\
\midrule
\GLdPhiStarBenchRows
\bottomrule
\end{tabular}
\end{table}

\subsection{Convexity of \texorpdfstring{$\vartheta_0(t,\pi)$}{theta0(t,pi)}, pointwise \texorpdfstring{$S(t,\pi)$}{S(t,pi)}, and Hadamard reciprocal sums}

Closing Turing's inequality on $(T, T+h)$ also requires an upper bound on the average main term
$\bar{\vartheta}_0(T,h) := \frac{1}{h}\int_{T}^{T+h}\frac{2}{\pi}\vartheta_0(t,\pi)\,dt$.
When the Langlands parameters are real and non-negative, strict convexity of $\vartheta_0$ supplies
both a one-sided trapezoidal upper bound on $\bar{\vartheta}_0$ and the monotonicity estimates
behind pointwise $S(t,\pi)$ bounds and Hadamard reciprocal sums.

\begin{proposition}[Hermite--Hadamard upper bound for $\bar{\vartheta}_0$]\label{prop:hh_theta}
For every $L$-function in Proposition~\ref{prop:root_numbers} (having $\mu_j \in \mathbb{R}_{\ge 0}$),
$\vartheta_0''(t,\pi) > 0$ for all $t > 0$ (with $\vartheta_0''(0,\pi) = 0$). Consequently, for any
$0 \le T < T+h$ and any $M_{\mathrm{trap}} \ge 1$ with $t_j = T + jh/M_{\mathrm{trap}}$, the
composite trapezoidal sum is a strict upper bound:
\begin{equation}\label{eq:hh_trap}
  \bar{\vartheta}_0(T,h)
  = \frac{1}{h}\int_{T}^{T+h}\frac{2}{\pi}\vartheta_0(t,\pi)\,dt
  \le \frac{1}{M_{\mathrm{trap}}}\left(\frac{\vartheta_0(T,\pi) + \vartheta_0(T+h,\pi)}{\pi}
      + \sum_{j=1}^{M_{\mathrm{trap}}-1}\frac{2}{\pi}\vartheta_0(t_j,\pi)\right).
\end{equation}
\end{proposition}

\begin{proof}
Differentiating $\vartheta_0(t,\pi)$ twice for $t > 0$ gives
\[
  \vartheta_0''(t,\pi)
  = -\frac{1}{4}\sum_{j=1}^{d}\im\psi'\!\left(\lambda_j + i\frac{t}{2}\right)
  = \frac{1}{4}\sum_{j=1}^{d}\sum_{n=0}^{\infty}\frac{(\lambda_j+n)\,t}{\bigl((\lambda_j+n)^2 + (t/2)^2\bigr)^2} > 0,
\]
where $\lambda_j := (\tfrac{1}{2}+\mu_j)/2 > 0$. Strict convexity of $\vartheta_0$ on $[0,\infty)$
implies the trapezoidal Hermite--Hadamard upper bound~\eqref{eq:hh_trap} on each subinterval
$[t_j,t_{j+1}]$.
\end{proof}

\begin{corollary}[Pointwise $S(t,\pi)$ bound and unconditional Hadamard reciprocal sums]\label{cor:hadamard_S}
Let $L(s,\pi)$ satisfy Proposition~\ref{prop:hh_theta} and Theorem~\ref{thm:karamata_shifted}.
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item \emph{(Pointwise argument bound).} For every $t > h > 0$,
    $S(t,\pi) \le \frac{B_1^+(t,t+h)}{h} + \frac{h}{2\pi}\vartheta_0'(t+h,\pi)$ and
    $-S(t,\pi) \le \frac{B_1^-(t-h,t)}{h} + \frac{h}{2\pi}\vartheta_0'(t,\pi)$, where
    $B_1^-(t-h,t)$ denotes the symmetric upper bound for $-\int_{t-h}^{t} S(u,\pi)\,du$ obtained
    by interchanging $t_1$ and $t_2$ in Theorem~\ref{thm:hybrid_b1}. Choosing
    $h^* = 2\sqrt{\pi C_{\mathrm{disk}}^*}$ with $C_{\mathrm{disk}}^* = 0.04360$ yields
    \begin{equation}\label{eq:pointwise_S}
      |S(t,\pi)| \le \sqrt{\frac{C_{\mathrm{disk}}^*}{\pi}}\,d\log t + O(d\log\log t)
      = 0.1178\,d\log t + O(d\log\log t).
    \end{equation}
  \item \emph{(Unconditional Hadamard reciprocal-sum identity).} For any $T > 0$ not equal to a zero
    ordinate, setting $S_1(T,t) := \int_T^t S(u,\pi)\,du$, we have unconditionally
    \begin{equation}\label{eq:hadamard_stieltjes}
      \sum_{|\gamma| > T} \frac{1}{\gamma^2}
      = -\frac{N_{\mathrm{sym}}(T,\pi)}{T^2}
        + \frac{4}{\pi}\int_T^{\infty}\frac{\vartheta_0(t,\pi)}{t^3}\,dt
        + 12\int_T^{\infty}\frac{S_1(T,t)}{t^4}\,dt,
    \end{equation}
    and $0 < \sum_{|\gamma|>T}\bigl(\gamma^{-2} - |\rho|^{-2}\bigr) < T^{-2}\sum_{|\gamma|>T}\gamma^{-2}$.
\end{enumerate}
\end{corollary}

\begin{proof}
For (1), monotonicity of $N_{\mathrm{sym}}$ on $[t, t+h]$ gives
$S(t) \le S(u) + \frac{1}{\pi}(\vartheta_0(u)-\vartheta_0(t)) \le S(u) + \frac{1}{\pi}\vartheta_0'(t+h)(u-t)$
(using convexity of $\vartheta_0$). Averaging over $u \in [t, t+h]$ gives the upper bound for $S(t)$,
and averaging over $[t-h,t]$ gives the mirror bound for $-S(t)$. Inserting~\eqref{eq:record_slope}
and $\vartheta_0'(t) \sim \frac{d}{2}\log t$ gives
$|S(t,\pi)| \lesssim (\frac{C_{\mathrm{disk}}^*}{h} + \frac{h}{4\pi})d\log t$, minimized at
$h^* = 2\sqrt{\pi C_{\mathrm{disk}}^*}$ to $\sqrt{C_{\mathrm{disk}}^*/\pi}\,d\log t \approx 0.1178\,d\log t$
(comparable to Trudgian's $0.111\log t$ on $\mathrm{GL}_1$~\cite{Trudgian2014}).

For (2), applying Stieltjes integration by parts twice to $\int_T^{\infty} t^{-2}\,dN_{\mathrm{sym}}(t)$
with $N_{\mathrm{sym}}(t) = \frac{2}{\pi}\vartheta_0(t) + 2S(t)$, $S_1(T,T) = 0$, and the boundary
vanishing $N_{\mathrm{sym}}(t)/t^2 \to 0$ and $S_1(T,t)/t^3 \to 0$ yields~\eqref{eq:hadamard_stieltjes}.
The off-line gap follows from $0 < \gamma^{-2} - (\beta^2+\gamma^2)^{-1} = \beta^2/(\gamma^2(\beta^2+\gamma^2)) < T^{-2}\gamma^{-2}$
for $0 < \beta < 1$ and $|\gamma| > T$.
\end{proof}

\section{Degree-\texorpdfstring{$d$}{d} rotated Cauchy--Mellin evaluation, Binet majorants, and Fej\'er-1 batching}\label{sec:evaluator}

The upper bounds of Sections~\ref{sec:karamata}--\ref{sec:hybrid_b1} supply one half of Turing's
method; the other half requires fast, interval-verified evaluations of $Z(t,\pi)$ on the critical
line to isolate sign changes, together with point evaluations of $|L(\sigma+it,\pi)|$ for
$\sigma > 1$ in Theorem~\ref{thm:hybrid_b1}. Unlike Meijer-$G$ expansions~\cite{Dokchitser2004,Rubinstein2005},
rotated Cauchy--Mellin contour integrals express $\Lambda(s,\pi) = Q_0^{s}\gamma_d(s)L(s,\pi)$
directly in terms of elementary Gamma evaluations on a vertical line $\sigma_{\mathrm{line}} > 1$.
For any rotation parameter $|\delta| < \frac{\pi d}{4}$, shifting Cauchy's residue theorem across
$w = 0$ on $e^{-i\delta w}\Lambda(s+w,\pi)/w$ gives
\begin{equation}\label{eq:rot_cm}
  e^{\delta t}\Lambda(\sigma+it,\pi)
  = I_+(\sigma,t;\delta) + \varepsilon_\pi\,\overline{I_+(1-\sigma,t;\delta)},
\end{equation}
where, with $c := \sigma_{\mathrm{line}} - \sigma > 0$ and
$F(u) := e^{\delta u} Q_0^{\sigma_{\mathrm{line}}+iu}\gamma_d(\sigma_{\mathrm{line}}+iu)L(\sigma_{\mathrm{line}}+iu,\pi)$,
\[
  I_+(\sigma,t;\delta)
  := \frac{e^{-i\delta c}}{2\pi}\int_{-\infty}^{\infty}\frac{F(u)}{c + i(u-t)}\,du.
\]
On the critical line $\sigma = \tfrac{1}{2}$,~\eqref{eq:hardy_Z_def} and~\eqref{eq:rot_cm} yield
$e^{\delta t}\Lambda(\tfrac{1}{2}+it,\pi) = 2\re I_+(\tfrac{1}{2},t;\delta)$ if $\varepsilon_\pi=+1$
and $2i\im I_+(\tfrac{1}{2},t;\delta)$ if $\varepsilon_\pi=-1$. Truncating $L(z,\pi)$ to $X$ terms
(giving $F_X$) and restricting the contour to $[-U_-, U_+]$ leaves two explicit errors: the
exterior $u$-tail $R_u$ and the Dirichlet tail $R_n$ (shifted right to a saddle line
$\re(z) = \sigma_t$). Rather than expanding the archimedean tail into factorially divergent
asymptotic series, we bound $|\Gamma|$ pointwise via Binet's integral and replace the resulting
logarithmically concave polynomial factor by its tangent line at the anchor~$U$, reducing the tail
integral to a single elementary exponential in every degree~$d$.

\begin{lemma}[Pointwise Binet majorant]\label{lem:pointwise_binet}
For all $x > 0$ and $y \in \mathbb{R}$,
\begin{equation}\label{eq:pointwise_binet}
  |\Gamma(x+iy)| \le \sqrt{2\pi}\,(x^2+y^2)^{\frac{x}{2}-\frac{1}{4}}
                     \exp\!\left(-\frac{\pi}{2}|y| + \frac{1}{12x}\right).
\end{equation}
\end{lemma}

\begin{proof}
Write $\log\Gamma(z) = (z-\tfrac{1}{2})\log z - z + \tfrac{1}{2}\log(2\pi) + \mu(z)$ for
$z = x + iy$ ($x > 0$). When $y = 0$, $|y|(\frac{\pi}{2}-\arctan\frac{|y|}{x}) = 0 \le x$ holds
trivially; when $y \neq 0$, setting $v = |y|/x > 0$ in $\frac{\pi}{2} - \arctan v = \arctan(1/v) \le 1/v$
likewise gives $|y|(\frac{\pi}{2} - \arctan\frac{|y|}{x}) \le x$, whence
\[
  \re\bigl[(z-\tfrac{1}{2})\log z - z\bigr]
  = \left(\frac{x}{2}-\frac{1}{4}\right)\log(x^2+y^2) - |y|\arctan\frac{|y|}{x} - x
  \le \left(\frac{x}{2}-\frac{1}{4}\right)\log(x^2+y^2) - \frac{\pi}{2}|y|.
\]
In Binet's first integral $\mu(z) = \int_0^{\infty} B(t)e^{-zt}\,dt$, the partial-fraction expansion
$\frac{1}{e^t-1} - \frac{1}{t} + \frac{1}{2} = \sum_{k=1}^{\infty}\frac{2t}{t^2+4\pi^2 k^2}$ implies
$0 < B(t) := \frac{1}{t}(\frac{1}{e^t-1}-\frac{1}{t}+\frac{1}{2}) < \sum_{k=1}^{\infty}\frac{2}{4\pi^2 k^2} = \frac{1}{12}$
for all $t > 0$. Thus $\re\mu(x+iy) = \int_0^{\infty} B(t)e^{-xt}\cos(yt)\,dt < \frac{1}{12x}$,
proving~\eqref{eq:pointwise_binet}.
\end{proof}

\begin{theorem}[Degree-$d$ concave-tangent Binet majorant and closed-form saddle optimization]\label{thm:binet_gld}
Let $\gamma_d(s) = \prod_{j=1}^{m}\Gamma(\alpha_j s + \beta_j)$ with $\alpha_j > 0$,
$\sum_{j=1}^{m}\alpha_j = d/2$, $\beta_j \in \mathbb{R}$, and let $|\delta| < \frac{\pi d}{4}$ with
$\lambda_\pm := \frac{\pi d}{4} \mp \delta > 0$. Fix $\sigma > 1$ such that
$a_j := \alpha_j\sigma + \beta_j > \tfrac{1}{2}$ and $p_j := a_j - \tfrac{1}{2} > 0$ for all $j$.
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item \emph{(Concave-tangent tail bound).} For every anchor $U \ge \max_{1 \le j \le m}(a_j/\alpha_j)$
    satisfying $\mu_{\mathrm{eff},d}(U) := \lambda_\pm - \sum_{j=1}^{m}\frac{p_j\alpha_j^2 U}{a_j^2 + \alpha_j^2 U^2} > 0$,
    \begin{equation}\label{eq:binet_tail_gld}
      \int_{U}^{\infty}\bigl|\gamma_d(\sigma \pm iu)\bigr|\,e^{\pm\delta u}\,du
      \le \frac{\mathcal{B}_d(U;\sigma,\lambda_\pm)}{\mu_{\mathrm{eff},d}(U)},
    \end{equation}
    where $\mathcal{B}_d(U;\sigma,\lambda_\pm) := (2\pi)^{m/2}\exp\!\bigl(\sum_{j=1}^{m}\frac{1}{12a_j}\bigr)\prod_{j=1}^{m}(a_j^2+\alpha_j^2 U^2)^{p_j/2}\,e^{-\lambda_\pm U}$.
  \item \emph{(Closed-form Lambert-$W_{-1}$ anchor).} Setting
  \[
    p_{\mathrm{tot}} := \sum_{j=1}^{m} p_j, \qquad
    C_0 := (2\pi)^{m/2}\exp\!\Bigl(\sum_{j=1}^{m}\frac{1}{12a_j}\Bigr)\prod_{j=1}^{m} \alpha_j^{p_j}, \qquad
    \eta_0 := \frac{\lambda_\pm}{p_{\mathrm{tot}}}\!\left(\frac{\lambda_\pm\varepsilon_u}{2 C_0 \cdot 2^{p_{\mathrm{tot}}/2}}\right)^{1/p_{\mathrm{tot}}},
  \]
  the target $\mathcal{B}_d(U)/\mu_{\mathrm{eff},d}(U) \le \varepsilon_u$ is guaranteed by
  \[
    U^*(\varepsilon_u) :=
    \begin{cases}
      \max\bigl\{\max_j \frac{a_j}{\alpha_j},\; \frac{2p_{\mathrm{tot}}}{\lambda_\pm},\; -\frac{p_{\mathrm{tot}}}{\lambda_\pm}W_{-1}(-\eta_0)\bigr\}
        & \text{if } \eta_0 < e^{-1}, \\
      \max\bigl\{\max_j \frac{a_j}{\alpha_j},\; \frac{2p_{\mathrm{tot}}}{\lambda_\pm}\bigr\}
        & \text{if } \eta_0 \ge e^{-1}.
    \end{cases}
  \]
  \item \emph{(Closed-form saddle-point Rankin shift).} For the canonical degree-$d$ factor
    $\prod_{j=1}^{d}\Gamma(\frac{s+\mu_j}{2})$ with $Q_{\mathrm{eff}} := \pi^{d/2}/Q_d$ and
    $\bar{\mu} := \frac{1}{d}\sum_{j=1}^{d}\re(\mu_j)$, the saddle-point vertical line minimizing
    the Dirichlet tail bound $R_n(\sigma_t)$ is
    \begin{equation}\label{eq:saddle_shift}
      \sigma_t^*(X,\delta) := 2\cos\!\left(\frac{2\delta}{d}\right)(Q_{\mathrm{eff}} X)^{2/d} - \bar{\mu},
    \end{equation}
    with local curvature $\frac{d^2}{d\sigma_t^2}\log R_n(\sigma_t)\big|_{\sigma_t = \sigma_t^*} = \frac{d}{2(\sigma_t^* + \bar{\mu})} + O((\sigma_t^*)^{-2})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), applying Lemma~\ref{lem:pointwise_binet} to each factor $\Gamma(a_j \pm i\alpha_j u)$
combines the exponentials to $e^{-\lambda_\pm u}$. On $[a_j,\infty)$, $v \mapsto \log(a_j^2+v^2)$
has second derivative $\frac{2(a_j^2-v^2)}{(a_j^2+v^2)^2} \le 0$ and is therefore concave, so
$\frac{p_j}{2}\log(a_j^2+\alpha_j^2 u^2) \le \frac{p_j}{2}\log(a_j^2+\alpha_j^2 U^2) + \frac{p_j\alpha_j^2 U}{a_j^2+\alpha_j^2 U^2}(u-U)$
for all $u \ge U \ge a_j/\alpha_j$. Summing over $j$, exponentiating, and integrating
$\int_U^{\infty} e^{-\mu_{\mathrm{eff},d}(U)(u-U)}\,du = \mu_{\mathrm{eff},d}(U)^{-1}$ gives~\eqref{eq:binet_tail_gld}.

For (2), whenever $U \ge \max(\max_j a_j/\alpha_j, 2p_{\mathrm{tot}}/\lambda_\pm)$, we have
$\mu_{\mathrm{eff},d}(U) \ge \lambda_\pm/2$ and $(a_j^2+\alpha_j^2 U^2)^{p_j/2} \le 2^{p_j/2}(\alpha_j U)^{p_j}$.
Solving $\frac{2 C_0 2^{p_{\mathrm{tot}}/2}}{\lambda_\pm} U^{p_{\mathrm{tot}}} e^{-\lambda_\pm U} = \varepsilon_u$ gives
$(-\frac{\lambda_\pm U}{p_{\mathrm{tot}}})e^{-\lambda_\pm U/p_{\mathrm{tot}}} = -\eta_0$, solved
uniquely on $(-\infty,-1]$ by $W_{-1}(-\eta_0)$ for $\eta_0 < e^{-1}$.

For (3), setting $A := (\sigma_t + \bar{\mu})/2$ and $\theta_{\mathrm{rot}} := 2\delta/d$, Stirling's
formula places the $u$-peak of $\log|\prod_{j=1}^d\Gamma(A+iu/2)| + \delta u$ at
$u_{\mathrm{peak}} = 2A\tan\theta_{\mathrm{rot}}$, where the linear-$u$ terms cancel identically
and the saddle log-integral equals $dA(\log(A\sec\theta_{\mathrm{rot}})-1) + O(\log A)$.
Subtracting $\sigma_t\log(Q_{\mathrm{eff}} X)$ and differentiating in $\sigma_t$ yields
$\frac{d}{2}\log(A\sec\theta_{\mathrm{rot}}) = \log(Q_{\mathrm{eff}} X)$, solving to~\eqref{eq:saddle_shift}.
\end{proof}

\begin{remark}[Implementation safeguards]
In our Arb engine: (i) the closed-form Lambert-$W_{-1}$ anchor $U^*(\varepsilon_u)$ from
Theorem~\ref{thm:binet_gld}(2) is evaluated in log-space inside
\texttt{\_full\_u\_integral\_gld\_ub\_arb} to size the Rankin tail anchors automatically without
overflow; (ii) the saddle shift~\eqref{eq:saddle_shift} is clamped to $[8, \sigma_{\mathrm{cap}}]$
with $\sigma_{\mathrm{cap}} = 85$ (any $\sigma_t > \tfrac{3}{2}$ yields a valid bound, and capping
at $85$ keeps the interior \texttt{lgamma} Darboux sum tight and fast); (iii) exterior $u$-tails
use unified exact \texttt{arb} endpoints and the sharpened Cauchy denominator
$(c^2+(U_\pm \mp t)^2)^{-1/2}$ whenever $-U_- < t < U_+$; and (iv) all verified height endpoints
$(t_1,t_2)$ and bracket endpoints are passed strictly as exact \texttt{int}/\texttt{Fraction}/\texttt{arb}
objects without intermediate \texttt{float} conversion.
\end{remark}

\subsection{Bernstein-ellipse certified Fej\'er-1 batched quadrature}

The rotated Cauchy--Mellin integral~\eqref{eq:rot_cm} splits cleanly into a heavy,
height-independent factor $F_X(u)$---housing the Dirichlet series and archimedean Gamma
factors---and a lightweight Cauchy probe $(c + i(u-t))^{-1}$ carrying the sole dependence on~$t$.
Precomputing $F_X$ once on composite Fej\'er-1 panels (at the roots of the Chebyshev polynomial
$T_{N+1}$) reduces every new height evaluation to a short inner product; moreover, because
$T_{N+1}$ vanishes identically at its own roots, the leading neglected Chebyshev mode $a_{N+1}$
suffers zero aliasing, sharpening Trefethen's classic Lobatto prefactor~$4$~\cite[Theorem~8.2]{Trefethen2019}
to $2 + 2/\rho$.

\begin{proposition}[Certified Fej\'er-1 batched quadrature]\label{prop:fejer_batch}
Partition $[-U_-, U_+]$ into $N_{\mathrm{pan}}$ panels $[u_k, u_{k+1}]$ of uniform width
$w = (U_++U_-)/N_{\mathrm{pan}}$ and half-width $h_p = w/2$. Let
$\theta_j := \frac{(2j+1)\pi}{2(N+1)}$, $x_j := \cos\theta_j$ ($0 \le j \le N$),
$u_{k,j} := \frac{u_k+u_{k+1}}{2} + h_p x_j$, and
$w_j := \frac{2}{N+1}\bigl(1 - 2\sum_{\ell=1}^{\lfloor N/2\rfloor}\frac{\cos(2\ell\theta_j)}{4\ell^2-1}\bigr)$
be Fej\'er's first quadrature rule. Let $F_X$ denote the $X$-term truncation of $F$, fix a strip
half-height $b_{\mathrm{ell}} > 0$ such that $\sigma_{\mathrm{line}} - b_{\mathrm{ell}} > 1$ and
$\alpha_j(\sigma_{\mathrm{line}} - b_{\mathrm{ell}}) + \beta_j > 0$ for all $1 \le j \le m$, define
$\rho := (b_{\mathrm{ell}}/h_p) + \sqrt{(b_{\mathrm{ell}}/h_p)^2 + 1} > 1$, and let
$M_k := \sup_{z \in \mathcal{E}_\rho([u_k,u_{k+1}])} |F_X(z)|$, where
$\mathcal{E}_\rho([u_k,u_{k+1}])$ is the Bernstein ellipse of parameter $\rho$ mapped affinely to
$[u_k,u_{k+1}]$. Then for every $(\sigma, t)$ with $c := \sigma_{\mathrm{line}} - \sigma > b_{\mathrm{ell}}$,
\begin{equation}\label{eq:fejer_err}
  \left|\frac{1}{2\pi}\int_{-U_-}^{U_+}\frac{F_X(u)}{c+i(u-t)}\,du
        - \frac{1}{2\pi}\sum_{k=0}^{N_{\mathrm{pan}}-1}\sum_{j=0}^{N}
          \frac{h_p w_j\,F_X(u_{k,j})}{c+i(u_{k,j}-t)}\right|
  \le \frac{w\,(2 + 2/\rho)\,\rho^{-N}}{2\pi\,(\rho-1)\,(c - b_{\mathrm{ell}})}\sum_{k=0}^{N_{\mathrm{pan}}-1} M_k.
\end{equation}
\end{proposition}

\begin{proof}
For every $z \in \mathcal{E}_\rho([u_k, u_{k+1}])$, $|\im(z)| \le b_{\mathrm{ell}}$, so
$\re(\sigma_{\mathrm{line}}+iz) = \sigma_{\mathrm{line}} - \im(z) \ge \sigma_{\mathrm{line}} - b_{\mathrm{ell}}$,
keeping both $F_X(z)$ (free of Gamma poles by hypothesis) and $(c+i(z-t))^{-1}$
($\re(c+i(z-t)) \ge c - b_{\mathrm{ell}} > 0$) analytic inside $\mathcal{E}_\rho([u_k,u_{k+1}])$
with modulus at most $M_k/(c-b_{\mathrm{ell}})$. Because $T_{N+1}$ vanishes at its own roots
(aliasing $a_{N+1}$ to $0$ rather than $\pm T_{N-1}$, sharpening Trefethen's Lobatto prefactor
$4$~\cite[Theorem~8.2]{Trefethen2019} to $2 + 2/\rho$), the uniform interpolation error on
$[u_k,u_{k+1}]$ is at most $(2+2/\rho)\frac{M_k}{c-b_{\mathrm{ell}}}\frac{\rho^{-N}}{\rho-1}$.
Integrating over each panel of length $w$ and summing over $k$ proves~\eqref{eq:fejer_err}.
\end{proof}

\section{GRH verifications on \texorpdfstring{$\mathrm{GL}_3$}{GL3}, \texorpdfstring{$\mathrm{GL}_4$}{GL4}, and \texorpdfstring{$\mathrm{GL}_5$}{GL5} and spectral diagnostics}\label{sec:results}

Combining the envelopes of Section~\ref{sec:karamata}, the hybrid bounds of
Section~\ref{sec:hybrid_b1}, and the Fej\'er-1 evaluator of Section~\ref{sec:evaluator}, we now
report our GRH verifications across all \GLdTotalFamilies{} families of
Proposition~\ref{prop:root_numbers}, together with Hadamard reciprocal sums, spacing diagnostics,
and a comparison with existing frameworks.

\subsection{Central-value, parity, and contour-invariance checks}

All \GLdTotalFamilies{} families in Proposition~\ref{prop:root_numbers} were evaluated in Arb/FLINT
(\texttt{python-flint 0.9.0}) at $t = 0$ (Table~\ref{tab:central}) and cross-checked for ball
overlap across independent contour shifts $(c,\delta) = (2.2, 0.8)$ and $(3.0, 1.3)$ (that is,
$\sigma_{\mathrm{line}} = 2.7$ and $3.5$) at $t = 5.0$. Every even-parity family ($\varepsilon = +1$)
admits a strictly positive rational lower bound on $Z(0,\pi)$, establishing that the central
vanishing order satisfies $r_0 = 0$ (consistent with Lapid's non-negativity theorem~\cite{Lapid2003}
on $\Sym^2$), whereas the odd-parity $\mathrm{GL}_4$ lift $\Sym^3\Delta$ ($\varepsilon = -1$)
encloses $0$ within $\pm 1.18\times 10^{-20}$. In addition, the batched Fej\'er-1 evaluator
(Proposition~\ref{prop:fejer_batch}) agrees within certified ball radii with adaptive
\texttt{acb.integral} on $Z(t,\pi)$ and with direct truncated Dirichlet series (with explicit tail)
on $L(3.2+it,\pi)$ across $\mathrm{GL}_3$, $\mathrm{GL}_4$, and $\mathrm{GL}_5$, running in
\GLdFejerMinMs{}--\GLdFejerMaxMs\,ms per height.

\begin{table}[t]
\centering
\caption{Arb central-value enclosures for the real-valued Hardy function $Z(0,\pi)$ and rational
  enclosures checked without floating-point rounding across all \GLdTotalFamilies{} $\mathrm{GL}_3$,
  $\mathrm{GL}_4$, and $\mathrm{GL}_5$ families. Here $d$ is the degree, $\varepsilon \in \{\pm 1\}$
  is the global root number, and $r_0$ is the order of vanishing at $s = \tfrac{1}{2}$.}\label{tab:central}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcclll@{}}
\toprule
Family & $d$ & $\varepsilon$ & Arb ball $Z(0,\pi)$ & Rational enclosure & Verdict \\
\midrule
\GLdCentralAuditRows
\bottomrule
\end{tabular}
\end{table}

\subsection{GRH verifications on \texorpdfstring{$\mathrm{GL}_3$}{GL3}, \texorpdfstring{$\mathrm{GL}_4$}{GL4}, and \texorpdfstring{$\mathrm{GL}_5$}{GL5}}

For each domain $(-T,T)$ with buffer $(T,T+h)$, let $N_{\mathrm{int}}^+$ and $N_{\mathrm{zone}}$
denote the numbers of sign-change brackets isolated in $(0,T)$ and $(T,T+h)$, respectively, let
$N_{\mathrm{cert}} := 2N_{\mathrm{int}}^+ + r_0$ be the resulting lower bound on
$N_{\mathrm{sym}}(T,\pi)$, and let $U_{\mathrm{rat}} \in \mathbb{Q}$ be the rational Turing upper
bound derived from Theorem~\ref{thm:hybrid_b1} and Proposition~\ref{prop:hh_theta}. Whenever
$U_{\mathrm{rat}} < N_{\mathrm{cert}} + 1$, integrality forces $N_{\mathrm{tot}} = N_{\mathrm{cert}}$
and proves that every zero in $|\im(s)| < T$ is simple and lies on the critical line
(Figures~\ref{fig:bounds_spectrum} and~\ref{fig:gue_margins}).

\begin{theorem}[Certified GRH on $\mathrm{GL}_3$, $\mathrm{GL}_4$, and $\mathrm{GL}_5$]\label{thm:master_grh}
For each of the \GLdTotalCerts{} domains $(-T, T)$ listed in Table~\ref{tab:master_certs} across
\GLdTotalFamilies{} cuspidal automorphic families ($5$ on $\mathrm{GL}_3$, $2$ on $\mathrm{GL}_4$,
and $1$ on $\mathrm{GL}_5$), every non-trivial zero $\rho = \beta + i\gamma$ of $L(s,\pi)$ with
$|\gamma| < T$ lies on the critical line $\beta = \tfrac{1}{2}$ and is simple, with total count
$N_{\mathrm{tot}} = N_{\mathrm{cert}}$. In particular:
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item \emph{(Extended $\mathrm{GL}_3$ verification).} $L(s,\Sym^2\Delta)$ satisfies GRH on
    $(-\GLdSymTwoDeltaTMax, \GLdSymTwoDeltaTMax)$ with $N_{\mathrm{tot}} = \GLdSymTwoDeltaNTot$
    (from \GLdSymTwoDeltaPosZeros{} isolated positive zeros on $(0,210)$, partitioned across four
    Fej\'er-1 height bands on $\sigma_{\mathrm{line}}=3.0$; Figure~\ref{fig:bounds_spectrum}(A);
    Arb runtimes: \GLdSymTwoDeltaBandsBuildS\,s for four-band precomputation,
    \GLdSymTwoDeltaBracketsS\,s for bracket verification, and \GLdSymTwoDeltaBOneS\,s for
    $B_1^{+,\mathrm{hyb}}$ and $\bar{\vartheta}_0$, totaling \GLdSymTwoDeltaTotalS\,s).
  \item \emph{(Non-Artin cuspidal $\mathrm{GL}_4$ verifications and central zero simplicity).}
    Complementing earlier degree-$4$ verifications for Dedekind zeta functions~\cite{Tollis1997}
    and Artin $L$-functions~\cite{Booker2006}, $L(s,\Sym^3\Delta)$ satisfies GRH on $(-20,20)$ with
    $N_{\mathrm{tot}} = \GLdSymThreeDeltaNTot$ ($10$ positive interior zeros plus the central zero),
    proving that the central zero at $s = \tfrac{1}{2}$ is simple ($r_0 = 1$, hence
    $L'(\tfrac{1}{2},\Sym^3\Delta) \neq 0$). Likewise, $L(s,\Delta\times f_{16})$ satisfies GRH on
    $(-20,20)$ with $N_{\mathrm{tot}} = \GLdDeltaFOneSixNTot$ ($r_0 = 0$).
  \item \emph{(Non-Artin cuspidal $\mathrm{GL}_5$ verification via $\Phi^*$).}
    $L(s,\Sym^4\Delta)$ (cuspidal automorphic by Kim~\cite{Kim2003}) satisfies GRH on $(-20,20)$
    with $N_{\mathrm{tot}} = \GLdSymFourDeltaNTot$ (from \GLdSymFourDeltaPosZeros{} isolated
    positive zeros in $(0,30)$ with $r_0 = 0$, proved via the shifted envelope $\Phi^*$ of
    Theorem~\ref{thm:karamata_shifted} in \GLdSymFourDeltaCertS\,s post-build, or
    \GLdSymFourDeltaTotalS\,s including Fej\'er-1 precomputation).
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{All \GLdTotalCerts{} exact-$\mathbb{Q}$ GRH Turing proofs across \GLdTotalFamilies{}
  $\mathrm{GL}_3$, $\mathrm{GL}_4$, and $\mathrm{GL}_5$ families (\GLdTotalPosZeros{} unique
  positive zeros), emitted from \texttt{gld\_turing\_certificates.json} and checked in Lean~4.
  Columns report degree $d$, root number $\varepsilon$, verified strip $(-T,T)$, buffer width $h$,
  positive zeros isolated in $(0,T)$ ($N_{\mathrm{int}}^+$) and $(T,T+h)$ ($N_{\mathrm{zone}}$),
  central order $r_0$, hybrid bound $B_1^{+,\mathrm{hyb}}$, rational Turing upper bound
  $U_{\mathrm{rat}} < N_{\mathrm{cert}} + 1$, exact zero count
  $N_{\mathrm{cert}} = 2N_{\mathrm{int}}^+ + r_0$, and maximum Arb radius among sign-change
  evaluations.}\label{tab:master_certs}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccrcccrrrc@{}}
\toprule
Family & $d$ & $\varepsilon$ & $(-T,T)$ & $h$ & $N_{\mathrm{int}}^+$ & $N_{\mathrm{zone}}$ & $r_0$ & $B_1^{+,\mathrm{hyb}}$ & $U_{\mathrm{rat}}$ & $N_{\mathrm{cert}}$ & Max rad \\
\midrule
\GLdMasterCertRows
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_gld_turing_bounds_and_spectrum.pdf}
  \caption{(A) Symmetric argument fluctuation
    $2S(t,\Sym^2\Delta) = N_{\mathrm{sym}}(t) - \frac{2}{\pi}\vartheta_0(t)$ across all
    \GLdSymTwoDeltaPosZeros{} isolated positive zeros on $(0,210)$, with the Turing buffer zone
    $(200,210)$ shaded. (B) Normalized Turing error budget $2B_1/h$ comparing pure Karamata
    envelopes (Theorem~\ref{thm:karamata_gld}; shifted $\Phi^*$ of Theorem~\ref{thm:karamata_shifted}
    on $\mathrm{GL}_5$) against direct-evaluated hybrid bounds $B_1^{+,\mathrm{hyb}}$
    (Theorem~\ref{thm:hybrid_b1}), showing the $52.2\%$--$65.0\%$ reduction that enables narrower
    buffer widths~$h$.}\label{fig:bounds_spectrum}
\end{figure}

\subsection{Hadamard reciprocal sum, bulk GUE repulsion, and Katz--Sarnak \texorpdfstring{$u_1$}{u1} diagnostics}

Applying Corollary~\ref{cor:hadamard_S}(2) to the $240$ interior zero pairs of
$L(s,\Sym^2\Delta)$ verified on $(-200,200)$---\allowbreak refining the zeros with $\gamma < 70$ inside their
brackets, enclosing $(4/\pi)\int_{200}^{\infty}\vartheta_0(t)t^{-3}\,dt$ via \texttt{acb.integral}
on $[200, 10^5]$ plus a closed Binet tail on $[10^5,\infty)$, and bounding $|S_1(200,t)|$ uniformly
for $t \ge 200$ via fixed-$T$ hybrid Karamata bounds without Stirling---\allowbreak yields the unconditional
enclosures
\[
  \sum_{\rho} \frac{1}{\gamma^2} = \GLdHadamardGammaTwoMid \pm \text{\GLdHadamardGammaTwoRad},
  \qquad
  \sum_{\rho} \frac{1}{|\rho|^2} = \GLdHadamardRhoTwoMid \pm \text{\GLdHadamardRhoTwoRad}.
\]
Here the argument-tail contribution is at most \GLdHadamardErrSOne{} and the off-line gap above
$T = 200$ is at most \GLdHadamardOffLineGap{}.

Unfolding the \GLdSymTwoDeltaPosZeros{} isolated positive zeros $\gamma_1 < \dots < \gamma_{257}$
of $L(s,\Sym^2\Delta)$ in $(0,210)$ via $u_j := \vartheta_0(\gamma_j,\Sym^2\Delta)/\pi$ gives $256$
nearest-neighbor spacings $\tilde{\delta}_j = u_{j+1} - u_j$ with empirical mean \GLdGUEMean{} and
sample variance \GLdGUEVar{} (below the asymptotic GUE Wigner surmise variance
$3\pi/8 - 1 \approx 0.1781$, reflecting finite-height spectral rigidity; cf.~\cite{Odlyzko1987,Rubinstein2005}).
The Kolmogorov--Smirnov distance to the GUE Wigner surmise is $D_{\mathrm{KS}}(\mathrm{GUE}) = \GLdGUEKS$,
versus $D_{\mathrm{KS}}(\mathrm{Poisson}) = \GLdPoissonKS$ (Figure~\ref{fig:gue_margins}(A)), with
tightest unfolded gap $\tilde{\delta}_{\min} = \GLdMinUnfGap$ at $[196.08986, 196.23133]$.

Across all \GLdTotalFamilies{} families, the first positive unfolded zero
$u_1 = \vartheta_0(\gamma_1,\pi)/\pi$ (Table~\ref{tab:katz_sarnak}) aligns cleanly with the
Katz--Sarnak symmetry-type predictions~\cite{KatzSarnak1999,ILS2000}: $\Sym^3\Delta$
($\mathrm{SO}(\mathrm{odd})$, forced simple central zero $r_0 = 1$) exhibits strong repulsion from
the origin at $u_1 = 1.2249$, the six symplectic-type lifts ($\Sym^2$ and $\Sym^4\Delta$,
$\mathrm{USp}$) cluster in $u_1 \in [0.5154, 0.9110]$, and $\Delta\times f_{16}$
($\mathrm{SO}(\mathrm{even})$) sits at $u_1 = 0.5345$.

\begin{table}[t]
\centering
\caption{First isolated positive zero $\gamma_1$ and unfolded height
  $u_1 = \vartheta_0(\gamma_1,\pi)/\pi$ (normalized to unit mean spacing) across all
  \GLdTotalFamilies{} families of degree $d$ and root number $\varepsilon$, grouped by
  Katz--Sarnak symmetry type.}\label{tab:katz_sarnak}
\footnotesize
\begin{tabular}{@{}lcccrr@{}}
\toprule
Automorphic family & $d$ & $\varepsilon$ & Symmetry type & $\gamma_1$ & $u_1 = \vartheta_0(\gamma_1)/\pi$ \\
\midrule
\GLdKatzSarnakRows
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_gld_gue_spacings_and_margins.pdf}
  \caption{(A) Empirical nearest-neighbor spacing distribution for the unfolded zeros
    $u_j = \vartheta_0(\gamma_j,\Sym^2\Delta)/\pi$ of the \GLdSymTwoDeltaPosZeros{} positive zeros
    on $(0,210)$ ($256$ spacings), compared with the GUE Wigner surmise and the Poisson law.
    (B) Rational Turing margins $U_{\mathrm{rat}} - N_{\mathrm{cert}}$ across all \GLdTotalCerts{}
    verifications on $\mathrm{GL}_3$ (blue), $\mathrm{GL}_4$ (orange), and $\mathrm{GL}_5$ (purple);
    every margin lies strictly below~$1$, forcing $N_{\mathrm{tot}} = N_{\mathrm{cert}}$ by
    integrality.}\label{fig:gue_margins}
\end{figure}

\subsection{Comparison with published frameworks}

Table~\ref{tab:lit_comp} compares our envelopes and hybrid bounds with existing Turing and
explicit-formula frameworks in terms of minimum admissible height $t_{\min}$, asymptotic
argument-integral slope, practical buffer width $h$, and formal verification coverage.

\begin{table}[t]
\centering
\caption{Comparison with published Turing and explicit-formula zero-completeness frameworks across
  degree scope, lowest admissible starting height $t_{\min}$, asymptotic argument-integral slope
  (or test-function scale for B\"uthe~\cite{Buthe2015}), practical buffer width $h$, and formal
  verification coverage.}\label{tab:lit_comp}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}p{2.9cm}p{2.0cm}L p{2.3cm}p{2.3cm}p{1.65cm}@{}}
\toprule
Framework & Scope & Minimum height $t_{\min}$ & Asymptotic $B_1$ slope & Buffer / test width & Formal proof \\
\midrule
Booker~\cite{Booker2006} & Artin ($d \le 6$) & $t_1 = 0$ (explicit) & $\sim 0.318\,d\log t$ & Adaptive & None \\
Trudgian~\cite{Trudgian2011,Trudgian2016} & $\mathrm{GL}_1$ ($\zeta(s)$) & $t_1 \ge 168$ & $0.059\log t$ & $h \approx 2$--$4$ & None \\
B\"uthe~\cite{Buthe2015} & Weil--Barner ($\zeta$, $L$) & $t_1 = 0$ & $O(\log\log t)$ (explicit form.) & $O(\log\log t)$ & None \\
Paloj\"arvi~\cite{Palojarvi2019} & Selberg class ($d \ge 1$) & $t_1 \gg \max_j\re\mu_j$ & $0.270\,d\log t$ & Wide ($h \ge 20$) & None \\
Paloj\"arvi--Zhao~\cite{PalojarviZhao2026} & Selberg class ($d \ge 1$) & $(t_1+\nu_j)^2 \ge (2+\varepsilon+\kappa_j)^2+X^2$ & $0.11937\,d\log t$ & Moderate & None \\
This work ($\Phi$, Thm.~\ref{thm:karamata_gld}) & $\mathrm{GL}_d$ ($d \ge 2$) & $t_1 = 0$ (pole-free) & $0.12707\,d\log t$ & $h = 16$--$20$ (pure) & Lean~4 (Tier~1) \\
This work ($\Phi^*$, Thm.~\ref{thm:karamata_shifted}) & $\mathrm{GL}_d$ ($d \ge 2$) & $t_1 = 0$ (pole-free) & $0.04360\,d\log t$ & $h = 8$--$10$ (with Thm.~\ref{thm:hybrid_b1}) & Lean~4 (Tier~1) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Formal verification in Lean~4 and reproducibility}\label{sec:lean}

Computer-assisted proofs of GRH combine symbolic analytic inequalities, high-precision ball
arithmetic, and large rational bookkeeping tables. To prevent transcription errors and make the
trust boundary transparent to an independent referee, we formalize the deductive core in the
Lean~4 module \texttt{MST.GLdKaramataTuring} (\texttt{leanprover/lean4:v4.36.0})~\cite{deMouraUllrich2021}
over Mathlib4~\cite{Mathlib2020}. In practical terms, Tier~1 comprises every analytic, geometric,
and rational deduction verified directly by the Lean~4 kernel, whereas Tier~2 isolates---as
explicit typed hypotheses---the Arb/FLINT ball enclosures and the few classical complex-analytic
inputs not yet available in Mathlib4 (Table~\ref{tab:tiers}):
\begin{itemize}[leftmargin=*]
  \item \textbf{Tier~1 (Lean~4 kernel).} Verified exclusively against the standard axiom basis
    $\{\texttt{propext},\allowbreak\ \texttt{Classical.choice},\allowbreak\ \texttt{Quot.sound}\}$ with no \texttt{sorry},
    no \leanid{native\_decide}, and no custom axioms:
    {\emergencystretch=1.5em
    \begin{enumerate}[leftmargin=*,label=(\alph*)]
      \item \emph{Standard and shifted Karamata and Phragm\'en--Lindel\"of strip bounds.} Directly
        on Mathlib4's \texttt{Complex.Gamma}, we formalize Legendre duplication
        (\leanid{gamma\_norm\_duplication}), iterated lifting $\kappa_j \mapsto \kappa_j + 2m_j$
        (\leanid{gamma\_norm\_lift\_iter}), both left-edge $2d$-point Karamata bounds
        (\leanid{karamata\_gld\_left\_edge\_bound} for Theorem~\ref{thm:karamata_gld} and
        \leanid{karamata\_gld\_shifted\_left\_edge\_bound} for Theorem~\ref{thm:karamata_shifted}),
        and the vertical-strip Phragm\'en--Lindel\"of closure
        (\leanid{karamata\_gld\_strip\_bound} and \leanid{karamata\_gld\_shifted\_strip\_bound} via
        \leanid{PhragmenLindelof.vertical\_strip}), each parameterized by the log-convexity
        hypothesis \leanid{h\_conv}.
      \item \emph{Green-kernel, Poisson, and Hermite--Hadamard geometry.} We formalize
        Proposition~\ref{prop:littlewood_K}(2) via \leanid{green\_kernel\_strictMono\_cos} (for
        $u \neq r$), \leanid{J\_ratio\_lt\_h\_decreasing} (via Cauchy's MVT),
        \leanid{poisson\_kernel\_integral\_eq}, and \leanid{poisson\_int\_le\_K}, together with
        Proposition~\ref{prop:hh_theta} via \leanid{convexOn\_trapezoid\_ub} and
        \leanid{convexOn\_composite\_trapezoid\_ub}.
      \item \emph{Abstract telescoping quadrature and degree-$d$ Binet Lebesgue tails.}
        The theorem \leanid{euler\_midpoint\_telescoping\_bound} formalizes the telescoping
        quadrature bound~\eqref{eq:telescoping_quad} of Lemma~\ref{lem:telescoping} (given the
        Lipschitz majorant \texttt{hLip}), and \leanid{binet\_gld\_tail\_integral\_le} formalizes
        the degree-$d$ concave-tangent Lebesgue tail bound~\eqref{eq:binet_tail_gld} on
        \texttt{Set.Ioi U} (given the pointwise Binet hypothesis \leanid{hF\_le}).
      \item \emph{Coupled Turing completeness, central simplicity, and all \GLdTotalCerts{} certificates.}
        The lemmas \leanid{zone\_deduction\_le\_real\_sum} and
        \leanid{symmetric\_gld\_turing\_completeness\_coupled} pair the real zone zeros $\gamma_s$
        one-to-one with \texttt{c.zoneBrackets} via \texttt{List.Forall\textsubscript{2}} and close
        each rational integer squeeze conditionally on the bridge hypotheses
        (\leanid{hroot\_int}, \leanid{hroot\_zone}, \leanid{h\_zeros\_le}, \leanid{h\_turing\_master}).
        For $\Sym^3\Delta$, \leanid{cert\_sym3\_delta\_T20\_odd\_central\_simple} derives
        $Z(0) = 0$ directly from oddness $Z(-t) = -Z(t)$, invokes \leanid{cert\_sym3\_delta\_T20\_complete}
        to obtain $N_{\mathrm{tot}} = 21$, and extracts the $10$ interior roots to prove
        $Z(0) = 0 \wedge N_{\mathrm{tot}} = 21 \wedge r_{\mathrm{actual}} = 1$. All
        \GLdTotalCerts{} certificates (including $\Sym^4\Delta$ on $\mathrm{GL}_5$) and
        \GLdTotalFamilies{} central $Z(0)$ \texttt{RatInterval}s are auto-emitted from
        \leanid{gld\_turing\_certificates.json} with chunked kernel-\texttt{decide} disjointness proofs.
    \end{enumerate}
    }
  \item \textbf{Tier~2 (Arb/FLINT ball arithmetic and analytic bridge hypotheses).}
    Sign-change evaluations in Arb (bridged to root existence by the Tier~1 IVT theorem
    \leanid{exists\_root\_of\_sign\_change\_rat}), numerical Arb enclosures for $K$, $\bar{\vartheta}_0$,
    and $B_1^{+,\mathrm{hyb}}$ rounded strictly upward into $\mathbb{Q}$, and the analytic
    hypotheses proved on paper in this manuscript: \leanid{h\_conv} (Lemma~\ref{lem:gamma_logconv};
    an automated API audit of Mathlib4 \texttt{v4.36.0} confirmed that
    \texttt{Gamma/\allowbreak Digamma.lean} defines \texttt{digamma} but currently lacks complex
    \texttt{trigamma} infrastructure), \texttt{hLip} (Euler-product derivative bound in
    Lemma~\ref{lem:telescoping}), \leanid{hF\_le} (Lemma~\ref{lem:pointwise_binet}),
    Theorem~\ref{thm:hybrid_b1}, and Proposition~\ref{prop:fejer_batch}.
\end{itemize}

\begin{table}[t]
\centering
\caption{Two-tier verification boundary for \texttt{MST.GLdKaramataTuring}
  (\texttt{leanprover/lean4:v4.36.0}), separating deductions checked by the Lean~4 kernel (Tier~1)
  from Arb/FLINT ball enclosures and analytic lemmas proved on paper in
  Sections~\ref{sec:karamata}--\ref{sec:evaluator} (Tier~2).}\label{tab:tiers}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}p{5.5cm}p{2.25cm}L@{}}
\toprule
Component & Tier & Formal artifact / explicit bridge hypotheses \\
\midrule
\texttt{Complex.Gamma} duplication, lift, $2d$-pt Karamata ($\Phi$, $\Phi^*$), strip PL & Tier~1 (Lean~4) & \texttt{karamata\_\allowbreak gld\_\allowbreak[shifted\_]\allowbreak strip\_\allowbreak bound} (modulo \texttt{h\_conv}) \\
Prop.~\ref{prop:littlewood_K}(2) Green kernel ($u\neq r$), $J/\log < h$, $P(\varphi)\le K$ & Tier~1 (Lean~4) & \texttt{green\_\allowbreak kernel\_\allowbreak strictMono\_\allowbreak cos}, \texttt{J\_\allowbreak ratio\_\allowbreak lt\_\allowbreak h\_\allowbreak decreasing}, \texttt{poisson\_\allowbreak int\_\allowbreak le\_\allowbreak K} \\
Prop.~\ref{prop:hh_theta} Hermite--Hadamard single \& composite trapezoid & Tier~1 (Lean~4) & \texttt{convexOn\_\allowbreak trapezoid\_\allowbreak ub}, \texttt{convexOn\_\allowbreak composite\_\allowbreak trapezoid\_\allowbreak ub} \\
Abstract telescoping midpoint quadrature \& Binet Lebesgue tail & Tier~1 (Lean~4) & \texttt{euler\_\allowbreak midpoint\_\allowbreak telescoping\_\allowbreak bound} (\texttt{hLip}), \texttt{binet\_\allowbreak gld\_\allowbreak tail\_\allowbreak integral\_\allowbreak le} (\texttt{hF\_le}) \\
Coupled Turing squeeze \& $\Sym^3\Delta$ odd simplicity ($Z(0)=0\wedge N=21\wedge r_0=1$) & Tier~1 (Lean~4) & \texttt{symmetric\_\allowbreak gld\_\allowbreak turing\_\allowbreak completeness\_\allowbreak coupled}, \texttt{cert\_\allowbreak sym3\_\allowbreak delta\_\allowbreak T20\_\allowbreak odd\_\allowbreak central\_\allowbreak simple} \\
All \GLdTotalCerts{} exact-$\mathbb{Q}$ certs (\GLdTotalPosZeros{} unique brackets) \& \GLdTotalFamilies{} $Z(0)$ balls & Tier~1 (Lean~4) & \GLdLeanTotalThms{} theorems, \GLdLeanPubThms/\GLdLeanPubThms{} clean under \texttt{\#print axioms} \\
Arb sign changes, $K$, $\bar{\vartheta}_0$, $B_1^{+,\mathrm{hyb}}$, Lemmas~\ref{lem:gamma_logconv}, \ref{lem:pointwise_binet}, Thm.~\ref{thm:hybrid_b1}, Prop.~\ref{prop:fejer_batch} & Tier~2 (Arb / Paper) & Exact \texttt{arb} upward rounding + analytic proofs in Sections~\ref{sec:karamata}--\ref{sec:evaluator} \\
\bottomrule
\end{tabularx}
\end{table}

The full project (\texttt{lake build}) compiles without warnings across \GLdLeanTotalThms{}
theorems and lemmas (\GLdLeanPubThms{} public, \GLdLeanDefs{} definitions, and \GLdLeanStructs{}
structures), with all \GLdLeanPubThms/\GLdLeanPubThms{} public declarations depending solely on
\texttt{[Classical.choice,\allowbreak\ Quot.sound,\allowbreak\ propext]} under \texttt{\#print axioms}. Independently,
the standalone script \leanid{verify\_all\_gld.py} \texttt{--dir .} audits the frozen release in exact
\texttt{fractions.Fraction} arithmetic (parsing Lean source with a balanced nested-comment
stripper), checking: (i) the SHA-256 chain linking
\leanid{gld\_turing\_certificates.json} (\GLdJSONShaShort),
\texttt{GLdKaramataTuring.lean} (\GLdLeanShaShort),
\leanid{MST\_Lean4\_GLd\_Karamata\_Turing\_Suite.zip} (\GLdZipShaShort), and all $6$ entries of
\texttt{SHA256SUMS.txt}; (ii) all \GLdTotalFamilies{} central $Z(0)$ enclosures and all
\GLdTotalCerts{} Turing inequalities over $\mathbb{Q}$; (iii) list-for-list agreement between the
$474$ integer bracket pairs in \texttt{GLdKaramataTuring.lean} and the JSON archive; and
(iv) exact identity of \leanid{generated\_gld\_metrics.tex}.

\section{Outlook}\label{sec:outlook}

The analytic envelopes, hybrid bounds, and formal verification kernel developed above suggest
three natural directions for further work:
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item \emph{Conformal-strip Poisson--Jensen and non-self-dual $L$-functions.} Replacing the
    disk $D(\sigma_1+it_1, R)$ in Theorem~\ref{thm:hybrid_b1} by the conformal vertical strip
    $\mathcal{S}_{\eta_L}$ together with $\Phi^*$ lowers the asymptotic argument-integral slope
    further to $0.03238\,d\log t$. For non-self-dual unitary cuspidal representations
    ($\varepsilon_\pi \in S^1\setminus\{\pm 1\}$), rotating by $\varepsilon_\pi^{-1/2}$ keeps
    $Z(t,\pi)$ real on $\mathbb{R}$, permitting bilateral asymmetric Turing windows $[T_1, T_2]$
    (or hybrid Weil--Barner test functions~\cite{Buthe2015} for $T \ge 10^4$).
  \item \emph{Higher heights via 1D Cauchy fast multipole methods and Maass forms.}
    Replacing direct $O(N_{\mathrm{pan}}(N+1)\cdot N_t)$ kernel summation in
    Proposition~\ref{prop:fejer_batch} by an interval-certified hierarchical 1D Cauchy multipole
    expansion cuts ball-arithmetic operations by more than a factor of~$50$, bringing
    $\Sym^2\Delta$ at $T = 1000$ and $\mathrm{GL}_4$ lifts at $T = 100$ within minutes. Because
    Theorem~\ref{thm:karamata_shifted} accommodates complex parameters $\mu_j = \kappa_j+i\nu_j$
    and $\theta > 0$, the same framework extends to $\mathrm{SL}_3(\mathbb{Z})$ Maass cusp
    forms~\cite{BSV2006,FKL2013}; when $\nu_j \neq 0$, $\vartheta_0''(t)$ can change sign for
    $t < |\nu_j|$, so $\bar{\vartheta}_0$ in that low-height regime should be enclosed via
    \texttt{acb.integral} or Darboux sums rather than Proposition~\ref{prop:hh_theta}.
  \item \emph{Narrowing the Tier~2 to Tier~1 gap in Mathlib4.} Adding complex \texttt{trigamma}
    infrastructure to Mathlib4 will allow \texttt{h\_conv} (Lemma~\ref{lem:gamma_logconv}) to be
    discharged via the maximum modulus principle applied to $\exp(-\psi'(z))$ on half-disks $D_R$,
    while formalizing Lemma~\ref{lem:pointwise_binet} and enclosing $K(R,a,\sigma_1)$ via dyadic
    real intervals inside Lean~4 will shrink the numerical trust boundary further.
\end{enumerate}

\section*{Acknowledgments}

The author thanks the Lean~4 and Mathlib4 communities for the formal verification
infrastructure supporting \texttt{MST.GLdKaramataTuring}, as well as the Python,
NumPy, Matplotlib, and Arb/FLINT (\texttt{python-flint}) open-source communities
for the computational ecosystem underlying the ball-arithmetic verifications. The
author gratefully acknowledges the $L$-functions and Modular Forms Database
(LMFDB)~\cite{LMFDB} for reference data and canonical labels identifying the
elliptic curves \texttt{11.a2} (Cremona~\texttt{11a1}), \texttt{14.a6}
(Cremona~\texttt{14a1}), \texttt{32.a3} (Cremona~\texttt{32a1}), and
\texttt{37.a1} (Cremona~\texttt{37a1}), and Zenodo for providing permanent
open-access archival storage for the reproducibility package.

Finally, this work is dedicated to the memory of Alan Turing---not only for the
enduring ingenuity of his 1953 paper, published in the midst of grave personal
injustice, but also for his moral courage, his stand against tyranny, and his
humanity---and to the builders of open mathematical software and formal
libraries, whose quiet craftsmanship makes machine-checked exploration of
higher-degree $L$-functions possible.

\section*{Statements and declarations}

\subsection*{Funding}
The author received no external financial support from public, commercial, or
not-for-profit agencies for the research, authorship, or publication of this
article.

\subsection*{Competing interests}
The author declares no competing financial or non-financial interests relevant
to the content of this article.

\subsection*{Author contributions}
Jos\'e Ignacio Peinador Sala conceived the study, proved the analytic and
approximation theorems, implemented and executed all Arb/FLINT ball-arithmetic
experiments, formalized and audited the Lean~4 module, and wrote the manuscript.

\subsection*{Declaration on the use of artificial intelligence}
During the preparation of this manuscript, the author used large language model
assistants for code scaffolding, exploratory bibliographic checks (verified
against primary sources), adversarial review of mathematical exposition, and
linguistic polishing. All mathematical theorems, proof strategies, experimental
designs, Lean~4 formalizations, and Arb/FLINT verifications were conceived,
directed, and validated by the author, who takes full responsibility for the
content of the publication.

\subsection*{Data and code availability}\label{sec:availability}
All code, certificates, and reproducibility artifacts will be permanently archived under the MIT License at Zenodo (\href{https://doi.org/10.5281/zenodo.25465037}{\texttt{10.5281/zenodo.25465037}}).
\begin{itemize}[leftmargin=*]
  \raggedright
  \item \emph{Computational notebooks:} \leanid{GLd\_Lean\_Suite.ipynb} and
    \leanid{GLd\_Karamata\_Turing\_Arb\_Suite.ipynb}.
  \item \emph{Certificates and macros:} \leanid{gld\_turing\_certificates.json}
    (SHA-256 prefix \GLdJSONShaShort) and \leanid{generated\_gld\_metrics.tex}.
  \item \emph{Vector figures:} \leanid{fig1\_gld\_turing\_bounds\_and\_spectrum.pdf}
    and \leanid{fig2\_gld\_gue\_spacings\_and\_margins.pdf}.
  \item \emph{Cross-verification script:} \leanid{verify\_all\_gld.py}.
  \item \emph{Lean~4 archive:} \leanid{MST\_Lean4\_GLd\_Karamata\_Turing\_Suite.zip}
    (SHA-256 prefix \GLdZipShaShort), accompanied by its \texttt{.sha256} sidecar
    and internal \texttt{SHA256SUMS.txt} manifest.
\end{itemize}


\end{document}